\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,microtype,xcolor}
\ifPDFTeX\microtypesetup{expansion=false}\fi
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,
  urlcolor=blue!50!black,bookmarksdepth=1,unicode]{hyperref}
\hypersetup{pdftitle={Perverse filtrations on Ngô fibrations and multiplicative χ-independence},
  pdfauthor={Yexu Xing},pdflang={en}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\HH}{\mathbb H}
\newcommand{\cH}{\mathcal H}
\newcommand{\pH}{{}^p\!\cH}
\newcommand{\ptau}{{}^p\!\tau}
\newcommand{\cA}{\mathcal A}
\newcommand{\cV}{\mathcal V}
\newcommand{\cU}{\mathcal U}
\newcommand{\sm}{\mathrm{sm}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\RHom}{R\!\operatorname{Hom}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\Dmod}{D(\gr E)}
\newcommand{\taglink}[1]{\href{https://stacks.math.columbia.edu/tag/#1}{#1}}
\newcommand{\IC}{\operatorname{IC}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\cF}{\mathcal F}
\newcommand{\cL}{\mathcal L}
\newcommand{\cM}{\mathcal M}
\newcommand{\cHom}{\mathcal Hom}
\newcommand{\cE}{\mathcal E}
\newcommand{\IH}{\operatorname{IH}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\aff}{\mathrm{aff}}
\newcommand{\cB}{\mathcal B}
\newcommand{\cR}{\mathcal R}

\title{Perverse filtrations on Ng\^o fibrations\\
       and multiplicative $\chi$-independence}
\author{Yexu Xing}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $\beta$ be an ample integral divisor class on a smooth complex
del Pezzo surface $S$. We study the support map for $H$-semistable
pure one-dimensional sheaves of class $\beta$ and Euler characteristic
$\chi$. We construct a canonical algebra on the associated graded of
intersection cohomology for the perverse filtration and prove that
it is independent of $\chi$ and the polarization $H$. When
$\gcd(H\cdot\beta,\chi)=1$ for both choices of data, the comparison
preserves the graded cup product and identifies the symbols of all
normalized tautological classes. In this case a line bundle on $S$
whose intersection with $\beta$ equals the change in $\chi$ also
induces an isomorphism of relative Chow motives.

The proof uses an extension theorem for $\delta$-regular projective
Ng\^o fibrations over the same smooth base. Suppose the fibers are
smooth and connected over a common dense open and have rank-one top
cohomology on the boundary strata where codimension equals affine
rank. Then maps of first cohomology local systems classify graded
algebra maps between the perverse graded direct images. For a common
group action, degree-preserving multilinear equivariant maps extend
even without the rank condition. We compute the associated graded
of the kernel of restriction.
For universal compactified Jacobians we obtain an intrinsic product
for every stability condition and determine when a global proper
small resolution exists.
\end{abstract}

\section{Introduction and main results}\label{sec:main}

On a smooth curve $C$, tensoring by a line bundle of degree $d'-d$
identifies $\Pic^d(C)$ with $\Pic^{d'}(C)$. The resulting map on
rational cohomology is independent of the line bundle. In a family
of curves the two Picard varieties can acquire different
compactifications over the boundary. We use the comparison on smooth
curves to identify the products on the perverse associated graded.

For sheaves on a del Pezzo surface, the support map supplies a
perverse filtration. We prove that the induced product on its
associated graded is independent of the Euler characteristic $\chi$
and of the polarization. When strictly semistable sheaves occur, we
work with intersection cohomology. The same extension problem arises
over the stack of stable curves, where a global small resolution may
fail to exist.

The key point is that on the smooth locus the cohomology of an
abelian torsor is an exterior algebra on its first cohomology.
Intermediate extension can recover the individual exterior powers,
but the tensor product of two intermediate extensions need not be an
intermediate extension. To compare products we use the homology
action of the group on each family separately. We first prove a
restriction bound for equivariant operations, then use a splitting
of local systems to compare families with different acting groups.

\paragraph{Geometric hypotheses.}
All varieties, schemes and stacks are over $\mathbb C$. We use the
complex topology for sheaves of rational vector spaces, and write
$H^m(X)=H^m(X,\Q)$, with $H^m(X)=0$ for $m<0$.
Let $B$ be a smooth connected algebraic variety of dimension $b$.
Consider a projective surjection $h_X\colon X\to B$ and a smooth
separated commutative group scheme $\pi\colon G\to B$ of finite type
acting on $X$ on the left over $B$. For a complex point $y$ put
$X_y=h_X^{-1}(y)$ and $G_y=\pi^{-1}(y)$. For an integer $g\ge0$
assume at every $y\in B$ that
\begin{equation}\label{eq:hyp}
\begin{gathered}
 X\ \text{is smooth of pure dimension }b+g,\qquad
 X_y\ \text{is pure of dimension }g,\\
 G_y\ \text{is connected of dimension }g,\qquad
 \operatorname{Stab}_{G_y}(x)\ \text{is affine for all }x\in X_y .
\end{gathered}
\end{equation}
Here $\operatorname{Stab}_{G_y}(x)=\{t\in G_y:t\cdot x=x\}$.
Write $G_y^{\aff}$ for the maximal connected affine subgroup of $G_y$.
Stratify $B$ into finitely many smooth connected locally closed
algebraic strata adapted to the complexes in use. We require each
closure to be a union of strata. For a stratum $\Sigma$ and $y\in\Sigma$ put
\begin{equation}\label{eq:slack}
 c=\operatorname{codim}_B\Sigma,\quad
 \delta=\dim G_y^{\rm aff},\quad
 a=\dim(G_y/G_y^{\rm aff})=g-\delta,\quad
 \epsilon_\Sigma=c-\delta .
\end{equation}
We require $\delta$ to be constant on each stratum.
The condition of \emph{$\delta$-regularity} is $\epsilon_\Sigma\ge0$
for every $\Sigma$. Together with \eqref{eq:hyp}, these are the
hypotheses of \cite[Proposition~A.1]{Z}, including when $b\ne g$.

We use $\subset$ for inclusion and $\subsetneq$ for strict inclusion.
Let $j\colon U\hookrightarrow B$ be a dense Zariski open union of strata.
We say the boundary is \emph{strict} if
\begin{equation}\label{eq:strict}
             \epsilon_\Sigma\ge1\qquad(\Sigma\subset B\setminus U).
\end{equation}
Strata inside $U$ may have $\epsilon_\Sigma=0$. Refining the stratification
can only increase the difference in \eqref{eq:slack} at a given point.

For a family $h_Z$ of relative dimension $g$ put
$\mathcal D_U=\{\Sigma\subseteq B\setminus U:\epsilon_\Sigma=0\}$,
where $\Sigma$ runs over strata. When $\mathcal D_U\ne\varnothing$,
our \emph{rank condition} for $Z$ relative to $U$ is
\begin{equation}\label{eq:rank}
 \dim H^{2g}(Z_y,\Q)=1
 \quad\begin{cases}
 \text{for general }y\in B,\\
 \text{for every }y\in\Sigma,\quad\Sigma\in\mathcal D_U.
 \end{cases}
\end{equation}
We regard \eqref{eq:rank} as vacuous for a strict boundary. There is
no pointwise rank requirement on special fibers inside $U$.

\paragraph{Shifts and gradings.}
Let $C$ be an object of the bounded constructible derived category
$D^b_c(B,\Q)$. We write $\HH^m(B,C)=H^m(R\Gamma(B,C))$ for its
hypercohomology, $\cH^q(C)$ for its ordinary cohomology sheaves and
$\tau_{\le q}$ for ordinary truncation.
All tensor products of complexes are derived over $\Q$. We use
$C[n]^p=C^{p+n}$, $d_{C[n]}=(-1)^n d_C$, and the symmetry
$x\otimes y\mapsto(-1)^{pq}y\otimes x$ for cochains of degrees
$p,q$. Towers and modules are formed in the stable derived category
of sheaves.

Write $\ptau$ and $\pH$ for middle perverse truncation and cohomology. On each adapted stratum $\iota\colon\Sigma\hookrightarrow B$ of dimension $d_\Sigma$, the two conditions for perversity are
\begin{equation*}
 \cH^q(\iota^* C)=0\quad(q>-d_\Sigma),\qquad
 \cH^q(\iota^! C)=0\quad(q<-d_\Sigma)\,.
\end{equation*}
For a perverse sheaf $P$ on $U$, its intermediate extension $j_{!*}P=\operatorname{im}(\pH^0 j_!P\to\pH^0 Rj_*P)$ has no nonzero perverse subobject or quotient supported on $B\setminus U$~\cite[\S\S2.3, 2.7]{dCM}. Define
\begin{equation}\label{eq:Ai}
 K_X=Rh_{X*}\Q_X,\qquad A_{X,i}=(\pH^{b+i}K_X)[-b],\qquad
 A_X=\bigoplus_{i\in\mathbb Z} A_{X,i}.
\end{equation}
Thus $A_{X,i}[b]$ is perverse. In particular the normalization is
\[
 \operatorname{cofib}\big(\ptau_{\le b+i-1}K_X\longrightarrow
                      \ptau_{\le b+i}K_X\big)=A_{X,i}[-i].
\]
Over an open $U$ where $h_X$ is smooth,
$A_{X,i}|_U=(R^ih_{X*}\Q_X)|_U$ in ordinary degree zero.
For a family over another base we always use its own base dimension
in place of $b$. Indices range over $\mathbb Z$ with zero terms outside
the specified ranges.

Put $T=R^{2g-1}\pi_!\Q_G$, so $T_y\simeq H_1(G_y,\Q)$ by Poincar\'e duality. The exterior algebra $E=\bigwedge T$ lies in cohomological degree zero, with $E_{-q}=\bigwedge^q T$ for $q\ge0$ and $E_i=0$ for $i>0$. Its action has components $E_{-q}\otimes A_{X,i}\to A_{X,i-q}$. To obtain it we take
the ordinary truncation tower of the chain algebra acting on the perverse
tower of $K_X$, pass to successive quotients and shift every term
of index $i$ by $[i]$ as in \cite[pp.~31--33]{Z}. Section~\ref{sec:action}
details the construction. Write $\Dmod$ for the derived category of internally graded sheaves of left $E$-modules with degree-preserving maps. For $D,F$ in this category and $q,s\in\mathbb Z$, put
\begin{equation*}
 (F\langle s\rangle)_m=F_{m+s},\qquad
 \Ext^q_{E,s}(D,F)=\Hom_{\Dmod}(D,F\langle s\rangle[q])\,.
\end{equation*}
These shifts play different roles. A map into $F\langle s\rangle[q]$
has components $D_m\to F_{m+s}[q]$ and the internal shift does not
change the action. On an open $V$ replace $E$ by $E|_V$.

Let $\Delta\colon B\to B^2$ be the diagonal. For the external product
$h_X\times h_X\colon X\times X\to B^2$ define
\begin{equation}\label{eq:binary}
 D_X=\Delta^* A_{X\times X},\qquad
 (D_X)_m\simeq\bigoplus_{i+j=m} A_{X,i}\otimes A_{X,j}.
\end{equation}
For the projections $\pr_1,\pr_2$ of $B^2$ put $C\boxtimes D=\pr_1^*C\otimes\pr_2^*D$ and $E^{(2)}=\bigwedge(\pr_1^*T\oplus\pr_2^*T)$. The action on $D_X$ is restriction of scalars along $E\to\Delta^* E^{(2)}$ induced by $\lambda\mapsto(\lambda,\lambda)$ on $T$. This defines the action before any choice of notation for tensors of shifted complexes.

For a finite list $\mathbf X=(X_1,\ldots,X_r)$ of fibrations with
common $B,G,g$ and stratification, allow repetitions and take
$\Delta_r(y)=(y,\ldots,y)\in B^r$ for $r\ge1$. Set
\begin{equation}\label{eq:many}
 D_{\mathbf X}=\Delta_r^*A_{X_1\times\cdots\times X_r},
 \qquad (D_{\mathbf X})_m\simeq
 \bigoplus_{i_1+\cdots+i_r=m}
        \bigotimes_{k=1}^r A_{X_k,i_k}.
\end{equation}
The $E$-action is again induced by the diagonal on $T$, now with
$r$ components. Thus $D_{(X)}=A_X$ and $D_{(X,X)}=D_X$.
For $r=0$ put $D_\varnothing=\Q_B$ in internal degree zero with
the action by augmentation $E\to E_0=\Q_B$. We use the conventions $\sum_\varnothing=0$ and $\bigotimes_\varnothing=\Q_B$ over $B$.

\paragraph{Cup product.}
For integers $m,k$ use the normalization of \cite[Definition~1.1]{Z},
\begin{equation}\label{eq:filtration}
 P_kH^m(X)=\operatorname{im}\bigl\{\HH^m(B,\ptau_{\le b+k}K_X)
 \longrightarrow H^m(X)\bigr\},\qquad
 R_X^{m,k}=P_kH^m(X)/P_{k-1}H^m(X).
\end{equation}
Write $R_X=\Gr^P H^*(X)=\bigoplus_{m,k}R_X^{m,k}$. Throughout, we order bidegrees as \emph{cohomological degree, perverse index}. For $x\in P_iH^m(X)$ let $[x]_i$ denote its image in $\Gr_i^P H^m(X)=R_X^{m,i}$. Multiplicativity $P_i\smile P_j\subseteq P_{i+j}$ gives, for $y\in P_j H^n(X)$,
\begin{equation*}
 [x]_i[y]_j=[x\smile y]_{i+j}=(-1)^{mn}[y]_j[x]_i\in R_X^{m+n,i+j}\,.
\end{equation*}
Write $\overline\mu_X\colon D_X\to A_X$ for the morphism in $\Dmod$
obtained from the filtered diagonal pullback of \cite[Appendix~A]{Z}
by taking successive quotients and the shifts in \eqref{eq:Ai}.
Proposition~\ref{prop:lift} verifies its naturality and its relation to
this product.

We retain the shifts of the actual successive quotients in
\begin{equation}\label{eq:alg}
 \cR_X=\bigoplus_{i=0}^{2g}\cR_{X,i},\qquad
 \cR_{X,i}=A_{X,i}[-i],\qquad
 \mu_{i,j}\colon\cR_{X,i}\otimes\cR_{X,j}\to\cR_{X,i+j}.
\end{equation}
Here $\mu_{i,j}$ is the graded diagonal map before reindexing, and
the unit is induced by $\Q_B\to K_X$ in index zero. Terms outside
the displayed range are zero. By a graded commutative algebra object
we mean an associative unital commutative algebra in $D^b_c(B,\Q)$
with an additive internal grading. Commutativity uses the symmetry
of the shifted complexes, with no further sign from the internal
indices. Proposition~\ref{prop:algebra} verifies the algebra laws.

A morphism in $\Hom_{\mathrm{alg}}^{\mathrm{gr}}(\cR_X,\cR_Y)$ is
a family $a_i\colon\cR_{X,i}\to\cR_{Y,i}$ in $D^b_c(B,\Q)$ satisfying
\[
 a_0\eta_X=\eta_Y,\qquad
 a_{i+j}\mu^X_{i,j}=\mu^Y_{i,j}(a_i\otimes a_j)
 \quad(i,j\in\mathbb Z),
\]
where $\eta_X\colon\Q_B\to\cR_{X,0}$ and $\eta_Y$ are the units.
We write $\mathrm{Loc}(U)$ for finite-rank rational local systems
on $U$ with all morphisms of local systems. When the families have different acting groups, we index
$G,g,T,E$ by $Z=X,Y$.

For a common group $G$, a target $Y$ and $D=D_{\mathbf X}$, define
$\cE^q(V)=\Ext^q_{E|_V,0}(D|_V,A_Y|_V)$ for opens $V\subseteq B$.
These operations have no multiplicativity requirement. On a stratum
$\iota\colon\Sigma\hookrightarrow B$, use the local systems
\begin{equation}\label{eq:edge}
 C_{Z,i}=\cH^i\iota^* A_{Z,i},\qquad
 R_y=H_1(G_y^{\aff}),\qquad L_y=H_1(G_y/G_y^{\aff}).
\end{equation}
Here $R$ and $L$ denote the affine and abelian parts of $T|_\Sigma$,
respectively. They fit into $0\to R\to T|_\Sigma\to L\to0$.
In Hodge notation $T=R^{2g-1}\pi_!\Q_G(g)$ and
$R=W_{-2}(T|_\Sigma)$ for the weight filtration $W_\bullet$.
We refine the strata for these variations.
For $t\in\mathbb Z$, $V(t)=V\otimes\Q(t)$, where $\Q(t)$ has type
$(-t,-t)$, so weights decrease by $2t$. We omit twists in the
Betti category. Put $\det L=\bigwedge^{2a}L$ with
$\bigwedge^0 L=\Q_\Sigma$ and use $(-)^\vee$ for the linear dual.

\begin{mainthm}[Extension from an open set]\label{thm:extend}
Assume \eqref{eq:hyp} and $\delta$-regularity for each fibration.

\smallskip\noindent\textup{(i)}
Let $X,Y$ satisfy \eqref{eq:rank} for a common dense open $U$ over
which both maps are smooth with connected fibers. Allow distinct
$G_X,G_Y$ and distinct $g_X,g_Y$. For $Z=X,Y$ set
$V_Z=(R^1h_{Z*}\Q_Z)|_U$. The map
$a\mapsto (a_1|_U)[1]$ is a bijection
\begin{equation}\label{eq:faithful}
 \Hom_{\mathrm{alg}}^{\mathrm{gr}}(\cR_X,\cR_Y)
     \xrightarrow{\ \sim\ }
 \Hom_{\mathrm{Loc}(U)}(V_X,V_Y).
\end{equation}
For $f\colon V_X\to V_Y$ the inverse sends $f$ to the unique
algebra map with $a_i|_U=(\bigwedge^i f)[-i]$ for $i\ge0$.
This correspondence preserves
identities and composition.

\smallskip\noindent\textup{(ii)}
For inputs $X_1,\ldots,X_r$ and target $Y$ with one common group $G$,
take $D=D_{\mathbf X}$ as in \eqref{eq:many}, allowing $r=0$.
Here $U$ may be any dense Zariski open union of strata. The groups
$\cE^0$ form a sheaf on analytic opens. Restriction
\[
 \cE^0(B)=\Hom_{\Dmod}(D,A_Y)
  \longrightarrow\Hom_{D(\gr E|_U)}(j^*D,j^*A_Y)=\cE^0(U)
\]
is bijective if every input satisfies \eqref{eq:rank}. With no rank
hypotheses it is surjective and its kernel admits a finite filtration
with associated graded
\begin{equation}\label{eq:kernel}
 \bigoplus_{\substack{\Sigma\subset B\setminus U\\ c=\delta}}
 \ \bigoplus_{\substack{i_1,\ldots,i_r,k,n\ge0\\
             \sum i_\ell+k=2c+n}}
 H^0\!\left(\Sigma,\cHom\!\left(
 \Sym^n R\otimes\bigotimes_\ell C_{X_\ell,i_\ell},
 C_{Y,k}^{\vee}(-g-c)\otimes\det L
 \right)\right).
\end{equation}
Only $0\le i_\ell,k\le\min(c,2g)$ contribute. Here
$\cHom(P,Q)=P^\vee\otimes Q$ is the local system of all linear
maps. The filtration uses an order of the strata
and finite truncation filtrations. No splitting or preferred extension
is asserted.
\end{mainthm}

The \hyperref[proof:faithful]{proof of \textup{(i)} in Section~\ref*{sec:cup}}
uses only the two-sided rank case of \textup{(ii)}.
In \textup{(ii)} the \hyperref[proof:extend]{direct proof in Section~\ref*{sec:action}}
gives injectivity under the input conditions alone and bijectivity
when the target also satisfies \eqref{eq:rank}. For the general case
the \hyperref[proof:boundary]{weight argument in Section~\ref*{sec:hodge}}
gives surjectivity and computes the kernel. The terms $C_{Z,i}$ in
\eqref{eq:edge} occur after Lefschetz reflection and twist in top
fiber cohomology. For the Hesse pencil even positive symmetric powers
contribute (Proposition~\ref{prop:hesse} and Example~\ref{ex:dimension}).
Part~\textup{(i)} classifies algebra maps on the base. We do not
assert that all maps of the global cohomology rings arise this way.

\paragraph{Comparison by translations.}
For a common $G$ we will also use a geometric consequence of
Theorem~\ref{thm:extend}\textup{(ii)} over opens that can contain
singular fibers.
On an analytic open $V\subset B$ write $X_V=h_X^{-1}(V)$. A family of
local identifications on $U$ consists of an analytic open cover
$(V_\alpha)$ of $U$ and $G$-equivariant isomorphisms
$u_\alpha\colon Y_{V_\alpha}\to X_{V_\alpha}$ over $V_\alpha$.
We require that, locally on each overlap, $u_\beta=t_s\circ u_\alpha$
for a holomorphic section $s$ of $G$, where $t_s(x)=s(h_X(x))\cdot x$.
Two families are equivalent if the same condition holds on a common
refinement.

For a comparison $f\colon A_X\to A_Y$ write $f_i$ for its internal components. Its total external square over $B^2$ has components $f^{(2)}_m=\bigoplus_{i+j=m}f_i\boxtimes f_j$. Write $f_D=\Delta^*f^{(2)}$.

Assume \eqref{eq:hyp}, $\delta$-regularity and \eqref{eq:rank} for
$X$ and $Y$. Any such family induces
a unique isomorphism $f\colon A_X\to A_Y$ in $\Dmod$ restricting to
the local pullbacks. The total external square of $f$ is
$E^{(2)}$-linear, and its diagonal pullback $f_D\colon D_X\to D_Y$ satisfies
\begin{equation}\label{eq:comparison}
                 f\circ\overline\mu_X=\overline\mu_Y\circ f_D .
\end{equation}
Consequently $\bigoplus_i f_i[-i]$, where $f_i$ are the components
of $f$, is an isomorphism $\cR_X\simeq\cR_Y$ of graded commutative
unital algebra objects in $D^b_c(B,\Q)$. It induces a bigraded
algebra isomorphism $R_X\simeq R_Y$. Both isomorphisms depend only on
the equivalence class of the local identifications and respect composition.
The \hyperref[proof:compare]{proof in Section~\ref*{sec:cup}} compares
the two inputs over $B^2$ before pulling back to the diagonal. For
any given $E$-linear $f$ with $E^{(2)}$-linear external square,
\eqref{eq:comparison} holds if it holds on $U$ in the corresponding
module category, by two-input injectivity.

\paragraph{Sheaves on del Pezzo surfaces.}
Let $S$ be a smooth projective del Pezzo surface, so $-K_S$ is ample.
Fix an ample integral divisor class $\beta$. Write
\[
 B=|\beta|,\quad b=\dim B,\quad
 g=1+\tfrac12\big(\beta^2+K_S\cdot\beta\big),\quad N=b+g=\beta^2+1 .
\]
We identify divisor classes with their cohomology classes.
For $L\in\Pic S$ we write $L\cdot\beta=\int_S c_1(L)\smile\beta$.
For an ample integral polarization $H$ and $\chi\in\mathbb Z$, set
$d=H\cdot\beta$. Call $\alpha=(H,\chi)$ \emph{admissible} if
$\gcd(d,\chi)=1$. For such a pair write
$M_\alpha=M^H_{\beta,\chi}$ for the moduli space of pure
one-dimensional sheaves $F$ with $c_1(F)=\beta$ and $\chi(F)=\chi$
that are stable for $H$.
Here $\chi(F)=\sum_j(-1)^j\dim H^j(S,F)$, and purity excludes
nonzero subsheaves of dimension zero. For such sheaves
Gieseker stability is the condition
\[
  \frac{\chi(F')}{H\cdot c_1(F')}<\frac{\chi}{d}
  \qquad (0\ne F'\subsetneq F).
\]
Semistability replaces $<$ by $\le$. The Hilbert--Chow morphism $h_\alpha\colon M_\alpha\to B$ sends $F$ to the divisor
defined by its zeroth Fitting ideal. The multiplicity of a component is the
length of $F$ at its generic point.
For this map write $A_{\alpha,i}=A_{M_\alpha,i}$,
$\cR_\alpha=\cR_{M_\alpha}$ and $R_\alpha=R_{M_\alpha}$.
For $y\in B$ let $C_y$ be its divisor and set
$B^\sm=\{y:C_y\text{ is smooth}\}$. Every $C_y$ is connected.
Indeed $H^1(S,\mathcal O_S(-\beta))=0$ by Serre duality and Kodaira
vanishing, so $H^0(C_y,\mathcal O_{C_y})=\mathbb C$. Thus the smooth
members are integral. For another admissible pair $\alpha'=(H',\chi')$
and $C=C_y$ with $y\in B^\sm$, choose $N_C\in\Pic^{\chi-\chi'}(C)$.
The geometric map and the cohomology comparison are given by
\begin{equation*}
 \begin{aligned}
 u_{N_C}\colon h_{\alpha'}^{-1}(y)=\Pic^{\chi'+g-1}(C)&\longrightarrow
 \Pic^{\chi+g-1}(C)=h_\alpha^{-1}(y),\qquad L\longmapsto L\otimes N_C,\\
 u_{N_C}^*\colon H^*(h_\alpha^{-1}(y))&\longrightarrow H^*(h_{\alpha'}^{-1}(y))\,.
 \end{aligned}
\end{equation*}
Translations in $\Pic^0(C)$ are homotopic to the identity, so
$u_{N_C}^*$ is independent of $N_C$. These maps identify the
cohomology local systems, since $N_C$ can be chosen locally in
families.

For a pure $N$-dimensional space $Z$ and a local system $\mathcal L$ on a smooth dense open $j\colon O\hookrightarrow Z$, use the perverse convention $\IC_Z(\mathcal L)=j_{!*}(\mathcal L[N])$. Write $\IC_Z=\IC_Z(\Q)$ and $\IC_Z^0=\IC_Z[-N]$. For a proper map $\rho\colon Z\to B$ to a smooth base of dimension $b$, set $K_Z=R\rho_*\IC_Z^0$ and
\begin{equation*}
 \IH^k(Z)=\HH^k(B,K_Z),\qquad
 P_i\IH^k(Z)=\operatorname{im}\big\{\HH^k(B,\ptau_{\le b+i}K_Z)\to\IH^k(Z)\big\}\,.
\end{equation*}
We use the same quotient notation $[x]_i$ and bidegree $(k,i)$ as in~\eqref{eq:filtration}. These conventions apply on Deligne--Mumford stacks by \'etale descent.

For any ample integral $H$ and $\chi\in\mathbb Z$, let
$M=\overline M^{H}_{\beta,\chi}$ be the projective moduli space of
$H$-Gieseker semistable pure one-dimensional sheaves of class $\beta$
and Euler characteristic $\chi$, up to S-equivalence. Two such sheaves
are S-equivalent when their Jordan--H\"older graded sheaves are
isomorphic. For the support map $h\colon M\to B$ put
\[
 K_M=Rh_*\IC_M[-N],\qquad
 A_{M,i}=(\pH^{b+i}K_M)[-b],\qquad
 \cR_M=\bigoplus_{i=0}^{2g} A_{M,i}[-i].
\]
For admissible data $M=M_\alpha$.

For an admissible pair put $h=h_\alpha$ and let $p_S,p_M$ denote
the projections from $S\times M$. Choose a universal sheaf $\cF$.
For $\kappa=p_S^*\kappa_S+p_M^*\kappa_M$ with $\kappa_S\in\Q\beta$
and $\kappa_M\in H^2(M)$ set
$\ch^\kappa=e^\kappa\ch(\cF)$ and let $\ch^\kappa_j$ denote its
degree-$2j$ part. We use $c_s(\gamma)$ for a tautological class
with insertion $\gamma$, reserving $c_1(L)$ for the ordinary first
Chern class of a line bundle $L$. For $s\ge0$ and
$\gamma\in H^a(S)$ set
\begin{equation*}
 c_s(\gamma)=p_{M*}\big(p_S^*\gamma\smile\ch^\kappa_{s+1}\big)
 \in H^{a+2s-2}(M),\qquad c_1(1)=c_1(\beta)=0\,.
\end{equation*}
The last two equations fix the twists uniquely~\cite[\S1.1, (1.3)]{Z}.
In fact, with $\eta=c_1(\mathcal O_B(1))$, the universal divisor gives
$\ch_1(\cF)=p_S^*\beta+p_M^*h^*\eta$.
Since $\ch_0(\cF)=0$, we have
$\ch^\kappa_2=\ch_2(\cF)+\kappa\ch_1(\cF)$.
Writing $\kappa_S=t\beta$ gives the explicit equations
\[
 t=-\frac{p_{M*}\ch_2(\cF)}{\beta^2},\qquad
 \kappa_M=-\frac{p_{M*}(p_S^*\beta\smile\ch_2(\cF))}{\beta^2}
             -t h^*\eta .
\]
Here $H^0(M)=\Q$ and $\beta^2>0$. Replacing $\cF$ by
$\cF\otimes p_M^*L$ subtracts $c_1(L)$ from $\kappa_M$, leaving
$\ch^\kappa$ unchanged. We suppress projection pullbacks below.
By \cite[Theorem~1.2]{Z},
$c_s(\gamma)\in P_s H^{a+2s-2}(M)$.
Its symbol $[c_s(\gamma)]_s$ has bidegree $(a+2s-2,s)$ and can
vanish. Extend linearly in $\gamma$ and use primes for $\alpha'$.

For a homogeneous basis $\mathcal G$ of $H^*(S)$ set
$\mathcal T=\Q[x_{s,\gamma}:s\ge0,\ \gamma\in\mathcal G]$.
The Chern weight $\mathrm{wt}_C(\prod_\ell x_{s_\ell,\gamma_\ell})
=\sum_\ell s_\ell$ is independent of the Hodge weight convention.
Let $I_\alpha$ be the kernel of the evaluation
$\mathcal T\to H^*(M_\alpha)$, $x_{s,\gamma}\mapsto c_s(\gamma)$.
Write $\operatorname{in}_{\mathrm{wt}_C}I_\alpha$ for the ideal
generated by the highest-weight parts of all nonzero elements of $I_\alpha$.

Finally let $\mathrm{CH}_N$ denote the Chow group of dimension-$N$
cycles with rational coefficients. When $L\cdot\beta=\chi'-\chi$
for $L\in\Pic S$, let $\Gamma_L^{\alpha,\alpha'}$ be the class of
the closure in $M_\alpha\times_B M_{\alpha'}$ of the graph
$F\mapsto F\otimes L$ over integral curves, oriented from $M_\alpha$
to $M_{\alpha'}$. We compose by refined intersection on the middle
space followed by proper pushforward.

\begin{mainthm}[Independence of Euler characteristic and polarization]\label{thm:main}
Fix the del Pezzo surface $S$ and ample class $\beta$ above.

\smallskip\noindent\textup{(i)}
For any ample integral $H$ and any $\chi\in\mathbb Z$, the object $\cR_M$ has a canonical graded
commutative unital algebra structure in $D^b_c(B,\Q)$. Translation
over smooth curves and intermediate extension give canonical algebra
isomorphisms for all pairs, compatible with composition. They induce
isomorphisms of bigraded algebras
\[
 \bigoplus_{k,i}\Gr_i^P\IH^k(\overline M^H_{\beta,\chi})
   \ \simeq\
 \bigoplus_{k,i}\Gr_i^P\IH^k(\overline M^{H'}_{\beta,\chi'}).
\]
The isomorphism of graded algebra objects on $B$ is uniquely
determined by the translation map on first cohomology over $B^\sm$.
For $x\in P_i\IH^k(M)$ and $y\in P_{2g-i}\IH^{2N-k}(M)$ one has
\begin{equation}\label{eq:traceIH}
 \operatorname{tr}_M\big([x]_i[y]_{2g-i}\big)
          =\langle x,y\rangle_{\IH(M)} ,
\end{equation}
where $\operatorname{tr}_M\colon\Gr_{2g}^P\IH^{2N}(M)=\IH^{2N}(M)\to\Q$ is integration and the right side is the intersection cohomology Poincar\'e pairing. The resulting pairings of complementary graded pieces are perfect.

\smallskip\noindent\textup{(ii)}
If $\gcd(H\cdot\beta,\chi)=\gcd(H'\cdot\beta,\chi')=1$, the two
perverse filtrations are multiplicative and the products are induced
by cup product. Write
\begin{equation}\label{eq:main}
 \Psi_{\alpha,\alpha'}\colon
 \bigoplus_{i=0}^{2g} A_{\alpha,i}[-i]
       \xrightarrow{\ \sim\ }
 \bigoplus_{i=0}^{2g} A_{\alpha',i}[-i]
\end{equation}
for the comparison. On hypercohomology this gives a canonical
isomorphism of unital bigraded $\Q$-algebras
\[
 \Phi_{\alpha,\alpha'}\colon
 \Gr^P H^*(M_\alpha,\Q)\xrightarrow{\ \sim\ }
 \Gr^P H^*(M_{\alpha'},\Q).
\]
For every $s\ge0$ and $\gamma\in H^*(S)$ we have
\begin{equation}\label{eq:symbol}
 \Phi_{\alpha,\alpha'}([c_s(\gamma)]_s)=[c'_s(\gamma)]_s .
\end{equation}
One may use a common divisor $D_0$ with $D_0\cdot\beta\ne0$,
imposing $\kappa_S\in\Q D_0$ and $c_1(1)=c_1(D_0)=0$ on both
spaces. In either normalization
$\operatorname{in}_{\mathrm{wt}_C}I_\alpha
=\operatorname{in}_{\mathrm{wt}_C}I_{\alpha'}$.
For any finite list of homogeneous $\gamma_\ell\in H^{a_\ell}(S)$
and integers $s_\ell\ge0$ with
$\sum_\ell(a_\ell+2s_\ell-2)=2N$ and $\sum_\ell s_\ell=2g$, one has
\[
 \int_M\prod_\ell c_{s_\ell}(\gamma_\ell)
     =\int_{M'}\prod_\ell c'_{s_\ell}(\gamma_\ell).
\]

\smallskip\noindent\textup{(iii)}
For admissible pairs and $L$ as above, $\Gamma_L^{\alpha,\alpha'}$
is an isomorphism of relative Chow motives over $B$. It induces
$\Psi_{\alpha,\alpha'}$ on perverse graded direct images. For a third
admissible pair $\alpha''$ and $K\in\Pic S$ with
$K\cdot\beta=\chi''-\chi'$ one has
\begin{equation}\label{eq:graph}
 \Gamma_K^{\alpha',\alpha''}\circ\Gamma_L^{\alpha,\alpha'}
   =\Gamma_{L\otimes K}^{\alpha,\alpha''}
   \quad\text{in }\mathrm{CH}_N(M_\alpha\times_B M_{\alpha''}).
\end{equation}
In particular this comparison exists for every admissible change of
polarization at fixed $\chi$, and for all admissible pairs if
$\gcd\{D\cdot\beta:D\in\Pic S\}=1$.
\end{mainthm}

Section~\ref{sec:geometry} gives two geometric proofs of the
coprime comparison. The \hyperref[proof:integral]{first} works over
integral curves. The \hyperref[sec:smoothproof]{second} starts on
smooth curves and uses only one-sided injectivity.
The \hyperref[sec:chern]{calculation of the symbols} uses Gysin maps for
length-one quotients. Intersection numbers also feature in the
announced work of Lim, Moreira and Pi discussed in \cite{Pi}.
The \hyperref[sec:semi]{proof of \textup{(i)}} uses the support
theorem of Maulik and Shen with Yuan's dimension bound and transport
from $\chi=1$. It assigns no cup product to unfiltered $\IH^*(M)$.
The \hyperref[proof:chow]{proof of \textup{(iii)}} controls the
dimension of the support of a composition by determinants on the
components. We assert neither multiplicativity on ordinary cohomology
nor independence of the cycle from the choice of $L$.

\paragraph{Universal compactified Jacobians.}
Now $g,n$ are nonnegative integers with $2g-2+n>0$.
Write $\cB=\overline{\cM}_{g,n}$ for the stack of stable $n$-pointed
curves of genus $g$, $b=3g-3+n$ for its dimension and
$\cM_{g,n}\subset\cB$ for the smooth curve locus.
For a curve $C$ let $\Gamma$ denote its dual graph, with a vertex
$v\in V(\Gamma)$ for each component $C_v$, an edge in $E(\Gamma)$ for
each node and a leg for each marking. Thus
$b_1(\Gamma)=|E(\Gamma)|-|V(\Gamma)|+1$.
A universal stability condition of degree $d\in\mathbb Z$ assigns
real weights $\phi_\Gamma(v)$ invariant under graph isomorphisms
preserving genera and markings, with
\begin{equation*}
 \sum_{v\in V(\Gamma)}\phi_\Gamma(v)=d,\qquad
 \phi_{\Gamma'}(w)=\sum_{v\in f^{-1}(w)}\phi_\Gamma(v)
 \quad\text{for every contraction }f\colon\Gamma\to\Gamma'\,.
\end{equation*}
Let $F$ be a coherent sheaf on $C$ without zero-dimensional torsion
and with $\dim_{\mathbb C(C_v)} F_{\eta_v}=1$ at the generic point
$\eta_v$ of each component, with $\chi(F)=d+1-g$. Write $\deg_D L=\sum_{C_v\subset D}\deg(L|_{C_v})$
for a line bundle $L$ on $C$. For a nonempty proper union $D$
of components put $F_D=(F|_D)/\mathrm{torsion}$, $\deg F_D=\chi(F_D)-\chi(\mathcal O_D)$ and $\phi(D)=\sum_{C_v\subset D}\phi_\Gamma(v)$. With $\omega_C$ the dualizing line bundle, the test for semistability is
\begin{equation}\label{eq:phitest}
 \chi(F_D)\ge\phi(D)-\tfrac12\deg_D\omega_C \qquad(\varnothing\ne D\subsetneq C)\,.
\end{equation}
Indeed $\deg_D\omega_C=-2\chi(\mathcal O_D)+\#(D\cap D^c)$, where $D^c$ is the complementary subcurve. This is the lower bound of~\cite[Definitions 3.2 and 4.1, (17)]{KP}. Applying it also to $D^c$ gives the upper bound, since $\deg F_D+\deg F_{D^c}$ equals $d$ minus the number of joining nodes at which $F$ is not locally free. Stability means strict inequality for all $D$. The condition is nondegenerate if every semistable sheaf is stable.

Let $\rho\colon Z=\overline J_{g,n}^{d,\phi}\to\cB$ be the relative
good moduli space of these semistable sheaves
\cite[Definitions 3.13--3.14 and Proposition 3.15]{Wu}.
Thus $Z$ is a Deligne--Mumford stack of dimension $N=b+g$ and $\rho$
is proper and representable. On an \'etale scheme chart $B\to\cB$,
write $Z_B=Z\times_{\cB}B$. The map $q\colon\mathfrak J_B\to Z_B$
from the stack of semistable sheaves rigidified by the common scalar
$\mathbb G_m$ is quasi-compact, the map
$\mathcal O_{Z_B}\to q_*\mathcal O_{\mathfrak J_B}$ is an isomorphism
and $q_*$ is exact on quasi-coherent sheaves. We retain the curve
stack as base throughout.

A proper small resolution is a representable proper morphism
$r\colon V\to Z$ from a smooth integral source which is an
isomorphism over a dense open substack and satisfies on charts
\begin{equation}\label{eq:small}
 \operatorname{codim}_Z\{z\in Z:\dim r^{-1}(z)\ge k\}>2k
 \qquad(k\in\mathbb Z_{>0})\,.
\end{equation}
We call it projective if it admits a single $r$-ample line bundle on all of $V$. A fine model is the rigidified moduli stack for a nondegenerate parameter $\phi'$ of the same degree. It is adjacent if $\phi$ lies in the closure of the chamber of $\phi'$, so every $\phi'$-stable sheaf remains $\phi$-semistable. On a chart we use the chambers of the pulled-back family. Its perturbation need not extend to a universal parameter on $\cB$.

\begin{mainthm}[Universal compactified Jacobians]\label{thm:jac}
\textup{(i)} For any $d,\phi$ as above there is a canonical bigraded unital
graded-commutative algebra
\[
             \bigoplus_{k,i}\Gr_i^P\IH^k(Z)
\]
independent of $d,\phi$, including degenerate conditions and $n=0$.
The comparisons come from translations over smooth curves and
intermediate extension. For nondegenerate stability the product is
induced by cup product. For any representable projective small
resolution $V\to Z$ with smooth source, the small-map identification
with $H^*(V)$ respects the perverse filtrations and the induced products
on their associated graded. The construction also commutes with
restriction to \'etale charts of the base. Such resolutions exist
\'etale locally.

\smallskip\noindent\textup{(ii)}
For each such $\phi$, the existence of a global proper small resolution
of $Z$, the existence of a global projective small resolution of $Z$
and the numerical condition below are equivalent.
\begin{equation}\label{eq:global}
 n\ge1 \qquad\text{or}\qquad
 \bigl(n=0\ \text{and}\ \gcd(d+1-g,2g-2)=1\bigr).
\end{equation}
In the affirmative cases an adjacent fine model suffices. The necessity
holds without any moduli interpretation of the resolution.
\end{mainthm}

The \hyperref[sec:jac]{proof of \textup{(i)} in Section~\ref*{sec:small}} uses full support to prove smallness and constructs the product by comparison with a reference family whose total space is smooth.
This gives an intersection-cohomology version of the extension asked
for in \cite[Question A]{Wu}. For marked curves with nondegenerate
stability the intrinsic ring was studied in \cite[Theorem 0.6 and
Remark 0.7]{BMSY}. The sign in commutativity uses $k$.
There is no claim of a cup product on unfiltered intersection cohomology.

Kass and Pagani give this numerical criterion for existence of
nondegenerate parameters \cite[Remark 5.12]{KP}. Pagani and Tommasi
prove the unmarked restriction for fine compactified universal Jacobians
\cite[Theorem 1.2]{PT}. The \hyperref[sec:global]{proof of \textup{(ii)} in Section~\ref*{sec:small}}
uses fixed arcs on a local quotient to obstruct even a proper small
resolution. The comparison with arbitrary resolutions in \textup{(i)}
uses projectivity.

\paragraph{Relation to earlier work.}
Wang, Wang and Yu \cite[Theorem~3.5]{WWY} establish compatibility of
perverse truncations for equivariant pullbacks under an effective rank
condition. Their Assumption~3.2 includes equality of the base and fiber
dimensions. Zhao \cite[Appendix~A]{Z} develops the diagonal argument
for the dimensions used here. The estimate in
\cite[Lemma~3.13 and proof of Proposition~3.14]{WWY} retains a term
depending on the stratum. We keep that term in the rational calculation
of \cite[(A.2)]{Z} and apply it to morphisms between different fibrations.
Each unit of $c-\delta$ gives two degrees of vanishing. These are the
two consecutive degrees used in the direct proof of Theorem~\ref{thm:extend}\textup{(ii)}.
At equality we use an additional estimate on the individual inputs
to obtain the same two vanishings in internal degree zero.

Maulik and Shen \cite[Theorem~0.1]{MS} established filtered additive
independence for toric del Pezzo surfaces. Yuan
\cite[Theorem~1.4]{Y} extended it to arbitrary del Pezzo surfaces.
Bae, Maulik, Shen and Yin \cite[\S0.6.2(iii)]{BMSY} attribute the plane
conjecture to Kononov, Lim, Moreira and Pi. Shen
\cite[\S5.4, p.~670, last paragraph]{Shen} records the expectation
of $\chi$-independence for the associated graded as an algebra object.
For fixed $H$, \eqref{eq:main} gives this statement under the ample
and coprime hypotheses above. The comparison also allows $H$ to vary.
A full linear system can include nonreduced divisors,
so a comparison confined to families of integral curves would leave a
boundary problem. Zhao \cite[Proposition~2.2 and Theorem~1.2]{Z}
proves multiplicativity and identifies the perverse and Chern filtrations.
We use the equivariant construction in that paper to compare the products.
The distinction between the resulting ring and ordinary cohomology is
already visible for plane quintics (Example~\ref{ex:five}).

For works with both a journal reference and an arXiv link, the
numbering in our citations follows the listed arXiv version.

\section{Extension of equivariant morphisms}\label{sec:action}

We prove one-sided injectivity and two-sided bijectivity in Theorem~\ref{thm:extend}\textup{(ii)} by bounding the local obstruction groups stratum by stratum. The source bound comes from the fiber dimension. For the target we lift $H_1(G_y/G_y^{\rm aff},\Q)$ to $H_1(G_y,\Q)$ and use the action of the lifted subspace on costalks. In this section and Section~\ref{sec:cup} we assume~\eqref{eq:hyp} and $\delta$-regularity, indicating where~\eqref{eq:rank} is needed. Write $A_i=A_{X,i}$ for now. The same bounds hold for $Y$. Write $\mathbb D_B C=R\cHom(C,\Q_B[2b])$ for Verdier duality in the Betti category.

By the decomposition theorem and
relative hard Lefschetz \cite[Theorems~1.6.1 and~1.6.3]{dCM}, applied to the
projective map from the smooth $X$,
\begin{equation}\label{eq:DT}
  K_X\simeq\bigoplus_{i=0}^{2g} A_i[-i],
  \qquad A_i\simeq A_{2g-i},\qquad
  \mathbb D_B A_i\simeq A_{2g-i}[2b]\simeq A_i[2b].
\end{equation}
To apply the quasi-projective formulation of relative hard Lefschetz,
fix an $h_X$-ample line bundle and check its Lefschetz maps over affine
opens in $B$. Over each such open a positive power gives a hyperplane
bundle on the quasi-projective inverse image. Passing to this power
rescales each map by a nonzero rational number, so the original maps
are isomorphisms locally and hence globally.
The last formula uses
$\mathbb D_B K_X\simeq K_X[2(b+g)]$ and Lefschetz symmetry.
The upper bound $2g$ follows from the fiber dimension and the perverse
support condition, and duality gives the lower bound. Each $A_i[b]$ is
semisimple perverse. We use a splitting of \eqref{eq:DT} for degree
bounds, degeneration and the verification of the algebra laws in
Section~\ref{sec:cup}. The maps in our theorems are independent of it.

\begin{lemma}\label{lem:stalk}
If $\cH^u(A_i)_y\ne0$, then $u\le i$. Suppose in addition that
$H^{2g}(X_z)$ has dimension one for general $z\in B$ and also for
$z=y$. Then equality is possible at $y$ only for $u=i=0$.
\end{lemma}
\begin{proof}
By proper base change and \eqref{eq:DT}, the group in question occurs,
after Lefschetz reflection, as a summand of
$H^{2g-i+u}(X_y)$. This gives the inequality.

For the equality case take a dense smooth open of the base over which
$h_X$ is smooth. The generic top local system is constant of rank one,
since the $g$th power of a relative ample class trivializes it.
Semisimplicity gives a summand $\Q_B[b]$ in $A_{2g}[b]$, the intermediate
extension of that system.
The constant summand already contributes one dimension to $H^{2g}(X_y)$.
If $i>0$ and $u=i$, the reflected summand contributes another at index
$2g-i\ne2g$, a contradiction.
\end{proof}

\paragraph{Chains and the exterior action.}
For a connected analytic open $O\subseteq B$ denote by $G(O)$ the
group of holomorphic sections. The period lattice and its real torus are
\[
 \Lambda_O=\ker\!\left(\exp\colon
  \Gamma(O,\operatorname{Lie}(G/B))\longrightarrow G(O)\right),
 \qquad H_O=\Lambda_O\otimes_{\mathbb Z}(\mathbb R/\mathbb Z).
\]
The element $\lambda\otimes t$ acts on $X_O=h_X^{-1}(O)$ by the section
$\exp(t\lambda)$. Let $\cA$ be the sheafification of the normalized
rational singular chains $C_k(H_O)$ in degree $-k$ with boundary
$\partial$ and shuffle product followed by multiplication. For
inversion $\nu$ on $H_O$, a chain $a\in C_k(H_O)$ and a cochain
$\varphi\in C^m(X_O)$, the left action of~\cite[p.~31]{Z} is
\begin{equation*}
 (a\cdot\varphi)(c)=\sigma_k\varphi((\nu_*a)\cdot c),\qquad
 \sigma_k=(-1)^{k(k-1)/2},\qquad d\varphi=\varphi\partial\,.
\end{equation*}
Here $c$ is a chain in $C_{m-k}(X_O)$ and the inner action uses the shuffle map with the group chain first. This gives the action on $K_X$, with $\cH^{-k}(\cA)_y\simeq\bigwedge^k T_y$.
Ordinary truncation $F_i\cA=\tau_{\le i}\cA$ acts on the tower
$\cV_i=\ptau_{\le b+i}K_X$. More explicitly,
$F_j\cA\otimes\cV_i\to K_X$ factors through $\cV_{i+j}$, since
tensoring with an ordinary complex in degrees $\le j$ raises the perverse
upper bound by at most $j$. This follows from the support inequalities for
ordinary cohomology sheaves. The adjunction for truncation gives the
compatible actions on towers as in \cite[p.~32]{Z}.

For a tower $D$ put $\gr_iD=\operatorname{cofib}(D_{i-1}\to D_i)$,
the derived successive quotient. Thus
$\gr_{-q}F\cA=(\bigwedge^q T)[q]$ and $\gr_i\cV=A_i[-i]$.
On graded complexes apply the reindexing functor
$\mathsf S(D)_i=D_i[i]$. Its ordered tensor comparison is
\begin{equation*}
 C_i[i]\otimes D_j[j]\longrightarrow(C_i\otimes D_j)[i+j],\qquad
 x\otimes y\longmapsto(-1)^{j(p-i)}x\otimes y
 \quad (x\in C_i^p)\,,
\end{equation*}
where $p$ is the degree before shifting~\cite[p.~33]{Z}. This monoidal functor takes $\gr F\cA$ to $E$ and $\gr\cV$ to $A_X$. We use it for the left action, retaining the original shifted complexes for cup products.

For a product over $B^r$ with $r\ge1$, use $G^r$.
Under relative K\"unneth, the total filtration on
$K_{X_1}\boxtimes\cdots\boxtimes K_{X_r}$ has successive quotients
\[
 \bigoplus_{i_1+\cdots+i_r=m}
 (A_{X_1,i_1}[-i_1])\boxtimes\cdots\boxtimes
 (A_{X_r,i_r}[-i_r]).
\]
This follows by taking successive cofibers in the $r$ indices.
The quotients become perverse after shift by $[rb+m]$ by exactness
of external products. Thus the total filtration is canonically the
perverse tower by truncation adjunction. Pullback along $\Delta_r$
gives \eqref{eq:many}, including \eqref{eq:binary}. The $E$-action
comes from sending a period to its diagonal tuple, as in the binary
case of \cite[pp.~31--32]{Z}. We use the action on product cochains
before making the K\"unneth identification.

\paragraph{Costalks along a stratum.}
Let $\iota\colon\Sigma\hookrightarrow B$ be a stratum as in
\eqref{eq:slack}, with $y\in\Sigma$. Set $\epsilon=\epsilon_\Sigma$. For integers $j,v$ put
\[
 W^v_j=\cH^v(\iota^! A_j)_y,\qquad W^v=\bigoplus_{j=0}^{2g}W^v_j .
\]
The action on $\iota^! A_X$ uses the natural map
$\iota^*E\otimes\iota^!A_X\to\iota^!(E\otimes A_X)$.
Duality on the smooth stratum and \eqref{eq:DT} give
\begin{equation}\label{eq:costalk}
 (W^v_j)^\vee\simeq\cH^{2c-v}(\iota^* A_j)_y,\qquad
 W^v_j\ne0\ \Longrightarrow\ v\ge c,\quad 2c-v\le j\le 2g-2c+v .
\end{equation}
Indeed the perverse costalk condition for $A_j[b]$ gives $v-b\ge-\dim\Sigma$.
Apply Lemma~\ref{lem:stalk} to $A_j$ and to $A_{2g-j}\simeq A_j$ for the two
bounds on $j$.

Choose a subspace $\widetilde L\subset T_y$ mapping isomorphically to
$L_y=H_1(G_y/G_y^{\rm aff},\Q)$ in \eqref{eq:edge}. It exists since the affine kernel is connected.
Thus $\dim \widetilde L=2a$. The calculation in \cite[pp.~33--34, proof of
Proposition~A.1]{Z} gives that $W^v$ is free as a graded module over
$\bigwedge \widetilde L$. In the notation there our $W^v_j$ has perverse index $b+j$
and ordinary costalk degree $v-b$. We recall why the assertion concerns
these individual costalk degrees. Local period loops for a basis of $\widetilde L$,
after clearing denominators, act by contractions $D_\lambda$ lowering
the internal index by one. Contracting a relative ample class gives
degree-one cup operators. Their anticommutator matrix with the contractions
is invertible, because on a closed orbit in each fiber component the
polarization pulls back by an isogeny from the abelian quotient. The affine
stabilizer hypothesis is used here. After inverting this matrix one gets
operators $B_\mu$ with
\[
 D_\lambda B_\mu+B_\mu D_\lambda=\delta_{\lambda\mu}\id,\qquad
 D_\lambda D_\mu+D_\mu D_\lambda=0
 \quad(1\le\lambda,\mu\le 2a),
\]
where $\delta_{\lambda\mu}$ is the Kronecker delta. As proved in the cited
calculation, these identities pass first to perverse cohomology and then to
$\cH^{v-b}\iota^!$, preserving $v$. Thus $\ker D_1=\operatorname{im} D_1$,
and the remaining pairs act on the quotient by $\operatorname{im} D_1$.
Iteration gives $\dim W^v=2^{2a}\dim(W^v/\widetilde L W^v)$, proving freeness by
lifting a homogeneous basis of the quotient. For $a=0$ this is automatic.

Write $(W^v)^{\widetilde L}$ for the subspace killed by every element of $\widetilde L$.
In each free summand this is the top exterior power, in internal degree
$2a$ below its generator. Consequently \eqref{eq:costalk} implies
\begin{equation}\label{eq:socle}
 ((W^v)^{\widetilde L})_j\ne0\quad\Longrightarrow\quad
 j\le 2g-2c+v-2a=v-2\epsilon .
\end{equation}

\paragraph{Restriction across a stratum.}\label{sec:strict}

Take $D=D_{\mathbf X}$ as in \eqref{eq:many} and target $A_Y$.
All graded objects in this calculation have finite internal range and bounded constructible terms. We use the shifts $[q]$ and $\langle s\rangle$ of Section~\ref{sec:main}.

\begin{proposition}[Estimate on a stratum]\label{prop:strict}
For $\iota\colon\Sigma\hookrightarrow B$ as in \eqref{eq:slack} one has
\begin{equation}\label{eq:local}
 \Ext^q_{\iota^*E,s}(\iota^*D,\iota^!A_Y)=0
                 \qquad(q<s+2\epsilon_\Sigma).
\end{equation}
The bound holds on every analytic open subset of the stratum.
Consequently $\Ext^q_{E,s}(D,A_Y)=0$ for $q<s$, also after restriction
to any analytic open subset of $B$.
\end{proposition}

\begin{proof}
Use the costalk spaces $W^v$ above for $Y$ and write
$\epsilon=\epsilon_\Sigma$. Put
$D_m^u=\cH^u(\iota^*D_m)_y$ and $D^u=\bigoplus_m D_m^u$.
By K\"unneth, if $D_m^u\ne0$ we can choose pairs $(i_k,u_k)$ such that
\[
 m=\sum_{k=1}^r i_k,\qquad u=\sum_{k=1}^r u_k,\qquad
 \cH^{u_k}(\iota^*A_{X_k,i_k})_y\ne0\quad(1\le k\le r).
\]
For $r=0$ both sums are zero. Lemma~\ref{lem:stalk} gives
\begin{equation}\label{eq:source}
          m-u=\sum_{k=1}^r(i_k-u_k)\ge0,\qquad i_k-u_k\ge0 .
\end{equation}

Filter the $E_y$-module $D^u$ by degrees $\le m$, which are preserved
since the generators lower degree. The successive quotients are sums
of trivial modules $\Q_m$ concentrated in internal degree $m$. A necessary
condition for $\Ext^n_{E_y,s}(\Q_m,W^v)\ne0$, for $n\ge0$, is
\begin{equation}\label{eq:koszul}
                         m-n+s\le v-2\epsilon .
\end{equation}
Indeed taking $\widetilde L$-invariants is right adjoint to inflation from
$E_y/(\widetilde L)=\bigwedge(T_y/\widetilde L)$. Its higher derived functors vanish on
$W^v$ since $W^v$ is free over the finite-dimensional Frobenius algebra
$\bigwedge \widetilde L$, hence injective there. Restriction of injectives to
$\bigwedge \widetilde L$ preserves injectivity by freeness of $E_y$ over that
subalgebra. Thus one computes the Ext group over $E_y/(\widetilde L)$ with target
$(W^v)^{\widetilde L}$. The Koszul resolution of $\Q_m$ over this exterior algebra
has its $n$th free term generated by $\operatorname{Sym}^n(T_y/\widetilde L)$
in internal degree $m-n$. The bound \eqref{eq:socle} gives
\eqref{eq:koszul}. This calculation requires a choice of $\widetilde L$ only at $y$.

We use the local-to-global calculation of \cite[pp.~34--35]{Z}.
Refine the strata so the ordinary cohomology sheaves of $\iota^*D$,
$\iota^!A_Y$ and the terms of $\iota^*E$ are local systems.
For these cohomology sheaves the local Ext sheaves are computed
fiberwise. In fact the normalized bar resolution uses terms induced
from tensor powers of the augmentation ideal
$I=\bigoplus_{j<0}\iota^* E_j$. Its $n$th cochain term takes internal
degree $s$ maps from $I^{\otimes n}\otimes\cH^u(\iota^*D)$ to
$\cH^v(\iota^!A_Y)$. These are local systems, and only finitely
many terms occur for fixed $s$ since the degrees in $I$ are negative
and the modules have finite internal range.

Truncating the complexes by ordinary cohomology and then taking
cohomology on $\Sigma$, a nonzero contribution to
$\Ext^q_{\iota^* E,s}(\iota^*D,\iota^! A_Y)$ must therefore have
some $m$ with $D_m^u\ne0$ and, for some sheaf cohomology degree
$p\ge0$ and local Ext degree $n\ge0$,
\begin{equation}\label{eq:critical}
 q=p+n-u+v\ \ge\ p+(m-u)+s+2\epsilon\ \ge\ s+2\epsilon .
\end{equation}
Here the first inequality is \eqref{eq:koszul}. A nonzero local Ext
for $D^u$ requires a nonzero group for some successive quotient by
the long exact sequences of the degree filtration.
This proves \eqref{eq:local}. The computation is unchanged on analytic
opens, since the local systems restrict and $p$ remains nonnegative.

For a closed stratum $\iota\colon\Sigma\hookrightarrow V$ in the current open set $V$, write $k\colon V\setminus\Sigma\hookrightarrow V$ for the complementary inclusion. Apply graded derived module Hom into $A_Y$
to the triangle
\[
             k_!k^*D\longrightarrow D\longrightarrow
             \iota_*\iota^*D\longrightarrow k_!k^*D[1].
\]
The projection formula on free terms of the bar resolution gives the
module adjunctions \cite[p.~35]{Z}. With $L^q_s(\Sigma)$ denoting
the Ext group on the left of \eqref{eq:local}, the resulting exact
sequence contains
\begin{equation}\label{eq:les}
 L^q_s(\Sigma)\longrightarrow \Ext^q_{E,s}(D,A_Y)
 \longrightarrow \Ext^q_{k^*E,s}(k^*D,k^*A_Y)
 \longrightarrow L^{q+1}_s(\Sigma).
\end{equation}
All terms are taken on the current open set or its indicated pieces.
Starting with any analytic open subset of $B$, remove strata by
successively choosing one closed in the remaining open set. The weak bound $q<s$ follows by induction from
$\epsilon_\Sigma\ge0$.
\end{proof}

\paragraph{The case of equality.}
For two inputs the pair $(q,s)$ in our convention corresponds to
$(q+b,s-b)$ in \cite[(A.2)]{Z}. The product occurs there at $(b,-b)$.
We first prove the \emph{one-sided injectivity} used below.\phantomsection\label{prop:weak}
Assume \eqref{eq:rank} only for the inputs.
We check $L^0_0(\Sigma)=0$ for each boundary stratum.
If $\epsilon_\Sigma>0$ this is \eqref{eq:local}. Otherwise
\eqref{eq:critical} forces $m=u$. Each difference $i_k-u_k$ in
\eqref{eq:source} then vanishes. Lemma~\ref{lem:stalk} gives $i_k=u_k=0$ for all $k$,
so $u=0$. But \eqref{eq:costalk} gives $q=p+n+v\ge c>0$,
a contradiction. Apply \eqref{eq:les} successively.

\begin{lemma}\label{prop:full}
If $X$ satisfies \eqref{eq:rank}, every $A_{X,i}[b]$ is the
intermediate extension of its restriction to $U$.
\end{lemma}
\begin{proof}
A simple summand supported on the boundary would, along a dense smooth
stratum of its support, give $W^c\ne0$. Indeed the summand there is a
local system shifted by $\dim\Sigma$ before the normalization $[-b]$,
and exceptional restriction on that support agrees generically with
ordinary restriction. A nonzero finite graded $W^c$ has a nonzero
element of least internal degree $j$, necessarily killed by $\widetilde L$.
By \eqref{eq:costalk} and \eqref{eq:socle},
$c\le j\le c-2\epsilon$. Thus $\epsilon=0$ and $j=c$.
This excludes a strict stratum. On any remaining stratum the top
cohomology hypothesis applies.
By \eqref{eq:costalk} we get $\cH^c(A_{X,c})_y\ne0$ for $c>0$,
contradicting Lemma~\ref{lem:stalk}. Semisimplicity now proves the claim.
\end{proof}

\begin{proof}[Direct proof of Theorem~\ref{thm:extend}\textup{(ii)} with rank conditions]\phantomsection\label{proof:extend}
Assume \eqref{eq:rank} for the inputs and target. On each boundary
stratum we claim that
\begin{equation}\label{eq:two}
               L^0_0(\Sigma)=L^1_0(\Sigma)=0 .
\end{equation}
For $\epsilon_\Sigma>0$ this follows from \eqref{eq:local}.
Suppose $\epsilon_\Sigma=0$. Apply Lemma~\ref{prop:full} separately
to every input and to the target. The strict stalk and costalk
conditions for intermediate extension \cite[\S2.7]{dCM} give
\begin{equation}\label{eq:gap}
 \begin{aligned}
  \cH^{u_k}(\iota^*A_{X_k,i_k})_y\ne0 &\ \Longrightarrow\ u_k\le c-1,\\
  \cH^v(\iota^!A_{Y,j})_y\ne0 &\ \Longrightarrow\ v\ge c+1 .
 \end{aligned}
\end{equation}
Indeed after shift by $[b]$ the strict bounds are
$u_k-b<-\dim\Sigma$ and $v-b>-\dim\Sigma$.

Consider a possible contribution to \eqref{eq:critical} with $s=0$.
If $m-u\ge2$, that formula already gives $q\ge2$.
If $m-u\le1$, at most one summand of \eqref{eq:source} is positive.
For every vanishing summand, the equality clause of
Lemma~\ref{lem:stalk} gives $(i_k,u_k)=(0,0)$.
Thus at most one input contributes to $u$, and \eqref{eq:gap}
gives $u\le c-1$. If none contributes, including for $r=0$, the
same bound holds since $c\ge1$. In either case with $m-u\le1$ we get
\[
                q=p+n-u+v\ \ge\ (c+1)-(c-1)=2 .
\]
This proves \eqref{eq:two} for every finite number of inputs.

Now \eqref{eq:les} makes each removal of a closed boundary stratum
an isomorphism in degree zero. This proves bijectivity.
For one input, an isomorphism extends to an isomorphism by extending
its inverse and applying injectivity to the compositions.

The sheaf assertion needs no rank hypothesis. Let
$\mathcal M=R\cHom_{E,0}(D,A_Y)$ be the derived sheaf of
internal-degree-zero $E$-linear maps from $D$ to $A_Y$. On each analytic
open $V$, $\HH^q(V,\mathcal M)$ is the corresponding Ext group of
internal shift zero. This follows by restricting the same module
resolution, or by derived sheaf Hom adjunction. Proposition~\ref{prop:strict}
annuls these groups for $q<0$. Taking stalks shows
$\mathcal M\in D^{\ge0}$ for the ordinary cohomological structure. Thus
\begin{equation}\label{eq:sheaf}
 \Hom_{D(\gr E|_V)}(D|_V,A_Y|_V)
       =\Gamma(V,\cH^0\mathcal M).
\end{equation}
In particular local equalities of such derived module maps suffice.
\end{proof}

\section{Cup products and maps of local systems}\label{sec:cup}

We explain how the actual cup product gives a morphism in the group
controlled by Proposition~\ref{prop:strict}. This step uses the filtered
module construction of \cite[proof of Proposition~A.1]{Z}, following
\cite[Theorem~3.5, Proposition~3.14 and Lemma~3.15]{WWY}.
We give the reindexing and the lifting argument because multiplicativity
of a filtration on global cohomology alone would not produce this morphism.

Use $\cV$ from Section~\ref{sec:action} and set
\[
 \cU_m=\Delta^*\ptau_{\le 2b+m}K_{X\times X},\qquad
 \gr_m\cU=(D_X)_m[-m].
\]
For an increasing tower $D$ let $D_\infty=\operatorname{colim}_m D_m$.
The diagonal of $X$ induces the cup morphism
$\mu\colon\cU_\infty=\Delta^*K_{X\times X}\to K_X=\cV_\infty$.
We use derived colimits and mapping complexes for towers, or equivalently
work in the stable derived $\infty$-category of sheaves.

\begin{proposition}\label{prop:lift}
The map $\mu$ lifts canonically to a map $\cU\to\cV$ of filtered
$F\cA$-modules. Its associated graded, after applying $\mathsf S$, is
a morphism
\begin{equation}\label{eq:mu}
                \overline\mu_X\in \Ext^0_{E,0}(D_X,A_X).
\end{equation}
The construction is natural for $G$-equivariant isomorphisms of
families over analytic opens.
Before reindexing, the graded map induces the product on $R_X$.
\end{proposition}

\begin{proof}
For towers $D,F$ the tensor product filtration is
$(D\star F)_m=\operatorname{colim}_{i+j\le m}D_i\otimes F_j$.
By \cite[pp.~31--32]{Z}, $\cU$ is an $F\cA$-module by the diagonal
on period loops, and $\mu$ is $\cA$-linear. In fact the diagonal map
of spaces is equivariant before cochains are taken. The action on
$\mathsf S\gr\cU$ is exactly the restriction of scalars used in
Section~\ref{sec:action}. This construction uses the cochains on the
product space to define the action.

For $\cV\langle s\rangle_m=\cV_{m+s}$ start at $s=b$.
The inverse image under the closed embedding $\Delta$ preserves perverse
upper bounds by the support condition. Thus $\cU_m$ has perverse degrees
at most $2b+m$, the cutoff defining $\cV\langle b\rangle_m$.
Truncation adjunction gives a lift of $\mu$ to
$\cU\to\cV\langle b\rangle$ unique up to contractible choice.
This holds for module maps as well. In each term of the free module
bar resolution the needed adjunction is for
$(F\cA)^{\star l}\star\cU$ with $l\ge0$. It has the same upper bound
by the ordinary truncation on $F\cA$. Passing to the limit of the mapping
spaces gives the module assertion \cite[p.~32]{Z}.

For a graded object $D$ write $ZD$ for the tower with terms $D_m$ and
zero transitions. The derived successive quotient functor is monoidal
from convolution to graded tensor product. Its right adjoint is $Z$,
also for modules over $F\cA$ and $\gr F\cA$, respectively
\cite[pp.~32--33]{Z}. In particular there is a triangle of filtered modules
\[
 \cV\langle s-1\rangle\longrightarrow\cV\langle s\rangle
 \longrightarrow Z((\gr\cV)\langle s\rangle)
 \longrightarrow\cV\langle s-1\rangle[1].
\]
For clarity, the tower adjunction results from prescribing a map
$D_m\to F_m$ together with its nullhomotopy on $D_{m-1}$ for each
term of a map $D\to ZF$. Applied to the free module resolution it gives
the module adjunction, since $\gr$ takes convolution powers to tensor
powers. Consequently the degree $l$ cohomology of the mapping complex
from $\cU$ to the third term is
\[
 H^l\RHom_{\gr F\cA}
       \bigl(\gr\cU,(\gr\cV)\langle s\rangle\bigr)
       =\Ext^{\,l-s}_{E,s}(D_X,A_X).
\]
Indeed $\mathsf S((\gr\cV)\langle s\rangle)_m
=A_{X,m+s}[-s]$. The action is unchanged since $E$ lies in cohomological degree zero. For $s=b,b-1,\ldots,1$ these groups vanish for
$l\le0$ by Proposition~\ref{prop:strict}, since $l-s<s$.
The mapping space into the third term is therefore contractible. At
each step the map to the middle term lifts uniquely up to contractible
choice to the first. This is the shift from $s=0$ to $s=-b$ in
\cite[Appendix~A]{Z} expressed with our two different initial cutoffs.
At $s=0$ in our indexing the graded map gives \eqref{eq:mu}.

All constructions restrict to analytic opens. For a local equivariant
isomorphism $u\colon Y_V\to X_V$, pullback intertwines the chain actions
and the diagonal maps. The perverse truncations are functorial, and so
are the external perverse towers before diagonal pullback. Transporting
the lift along $u$ thus gives another lift of the same equivariant
diagonal map on $Y_V$. The uniqueness just proved applies on $V$ by
Proposition~\ref{prop:strict}. Consequently the graded maps commute with
the pullbacks from $u$ and $u\times u$, even where the family is singular.

Where $h_X$ is smooth the normalized towers are ordinary truncations, so their
graded maps are induced on ordinary cohomology sheaves by $\mu$.
Globally, degeneration in \eqref{eq:DT} gives canonical identifications
\begin{equation}\label{eq:graded}
 R_X^{m,i}\simeq\HH^m(B,\gr_i\cV)=\HH^{m-i}(B,A_{X,i}).
\end{equation}
Indeed the maps from the cohomology of each truncation to the total
cohomology are injective, and the maps to the cohomology of the successive
quotients are surjective. A splitting proves these properties, while the
quotient identification uses just the tower maps.

The external product of the terms $\cV_i$ and $\cV_j$ maps to
$\ptau_{\le 2b+i+j} K_{X\times X}$ by perverse exactness. Pullback by
$\Delta$ followed by the lift lands in $\cV_{i+j}$. On the colimit
this is the usual cup product, proving multiplicativity. Passing to the
quotients in both inputs gives the component
\[
 (A_{X,i}[-i])\otimes(A_{X,j}[-j])
       \longrightarrow A_{X,i+j}[-i-j]
\]
of the graded lift by the total filtration description of
Section~\ref{sec:action}. Thus taking hypercohomology on the shifted
complexes gives the product on \eqref{eq:graded} with the usual signs.
\end{proof}

\begin{proposition}[The graded algebra object]\label{prop:algebra}
The maps $\mu_{i,j}$ in \eqref{eq:alg} and the unit in index zero
make $\cR_X$ a graded commutative unital algebra object in $D^b_c(B,\Q)$.
Under \eqref{eq:graded} its hypercohomology algebra is $R_X$.
\end{proposition}
\begin{proof}
Denote the cup product on $K_X$ by $\mu$ as above. It is associative,
commutative and unital in $D^b_c(B,\Q)$. Indeed $Rh_{X*}$ is the right
adjoint of the symmetric monoidal inverse image, so its product on
$K_X$ is adjoint to the tensor product of the two counits
$h_X^*K_X\to\Q_X$. Under relative K\"unneth and proper base change
this is precisely the pullback by the diagonal, since on $X$ the
two projections composed with the diagonal are both the identity.

Choose an isomorphism $\sigma\colon\bigoplus_i\cR_{X,i}\to K_X$
from \eqref{eq:DT}, adjusting it by the inverse of its automorphism
on each perverse cohomology sheaf so that it induces the identity
there. Write $\sigma_i$ for its inclusions and $\pi_k$ for the
projections of $\sigma^{-1}$. We have
\begin{equation}\label{eq:leading}
 \pi_k\mu(\sigma_i\otimes\sigma_j)=
 \begin{cases}
 0 & k>i+j,\\
 \mu_{i,j} & k=i+j .
 \end{cases}
\end{equation}
Here the equality at $i+j$ is read as zero when $i+j>2g$.
In fact truncating $\sigma$ identifies $\cV_m$ with the sum of the
terms of index at most $m$. Taking its external square and then
pulling back by $\Delta$ splits $\cU$ by total index, by
Section~\ref{sec:action}. The filtered map of
Proposition~\ref{prop:lift} therefore has zero components above total
index $i+j$, and its component at that index is the induced map on
successive quotients. The normalization of $\sigma$ identifies that
component with $\mu_{i,j}$. This proves \eqref{eq:leading} for any
such splitting.

For $i,j,k\ge0$ put $l=i+j+k$. In the product of three inputs with
the first two multiplied first, a summand of intermediate index
$d<i+j$ has final index at most $d+k<l$. Projecting the associativity
identity for $\mu$ to index $l$ consequently gives
\[
 \mu_{i+j,k}(\mu_{i,j}\otimes\id)
       =\mu_{i,j+k}(\id\otimes\mu_{j,k}).
\]
Both sides vanish if $l>2g$. Projecting commutativity to index $i+j$
gives commutativity for the derived symmetry on
$\cR_{X,i}\otimes\cR_{X,j}$. Finally $\Q_B[b]$ is perverse, so the
unit $\Q_B\to K_X$ factors through $\cV_0\simeq\cR_{X,0}$.
Projecting the two unit identities to index $i$ gives the unit laws.
The hypercohomology assertion follows from Proposition~\ref{prop:lift}.
\end{proof}

\paragraph{Descent of local translations.}\label{sec:compare}

There are two descent questions. The local geometric isomorphisms must
give the same maps on overlaps. We must also identify the action on
the two inputs of the product. We address the latter over the product
base, where the terms are shifts of perverse sheaves.

\begin{lemma}[Equivariance and intermediate extension]\label{lem:module}
Let $F$ be a graded algebra of ordinary constructible sheaves with
finite internal range on a smooth base of dimension $t$. Suppose the
terms of two graded $F$-modules become perverse after shift by $[t]$.
Then a degree-zero module morphism is determined by its underlying
morphism of graded complexes. This holds on analytic opens as well.
If the target in each degree after shifting has no subobject supported
outside a dense Zariski open $O$, any underlying graded map that is
$F$-linear on $O$ lifts uniquely to a module map. If the shifted
terms of a graded complex $M$ are intermediate extensions from $O$,
any $F|_O$-module structure on $M|_O$ extends uniquely to $M$.
\end{lemma}
\begin{proof}
For modules $M,N$ the mapping space is the limit of the cosimplicial
spaces of graded maps $F^{\otimes l}\otimes M\to N$ for $l\ge0$,
by the free module bar resolution. After the simultaneous shift by $[t]$,
the source has perverse degrees at most zero by the support condition
and the target is perverse. Each space is therefore discrete by
orthogonality for the perverse structure. Its limit is the ordinary
equalizer imposing compatibility with the two actions on maps at
level zero. In particular the forgetful map is injective.

For the second assertion write $a\colon M\to N$ for the underlying
graded map. For actions $\alpha_M,\alpha_N$ we must show
\[
   a\circ\alpha_M=\alpha_N\circ(\id_F\otimes a)
                   \colon F\otimes M\longrightarrow N .
\]
In degree $i$, the source shifted by $[t]$ lies in perverse degrees
$\le0$ by the support condition. The difference therefore factors
uniquely through $\pH^0((F\otimes M)_i[t])$ after shifting.
Since restriction to $O$ is perverse exact, the image of the resulting
perverse map is a subobject of $N_i[t]$ supported on the complement of $O$.
This image is zero by hypothesis. The equalizer description proves
both existence and uniqueness.

For the last assertion take any tensor power $F^{\otimes l}$.
In the group of graded maps $F^{\otimes l}\otimes M\to M$ restriction
to $O$ is bijective. Indeed, on any boundary stratum of codimension
$c$, the source has stalk degrees at most $c-1$ because the extra
factors are ordinary sheaves. The target has costalk degrees at least
$c+1$. Local Hom in degrees zero and one therefore vanishes, and
localization proves the assertion. Extend the action with $l=1$
and check its unit and associativity with $l=0,2$. All the mapping
spaces just used are discrete by the same perverse bound, so these
identities give the module structure in the derived category of
modules. Equivalently, the action diagrams with any number of
$F$-inputs and one $M$-input have discrete spaces of operations.
\end{proof}

\begin{lemma}\label{lem:external}
If every $A_{X,i}[b]$ is an intermediate extension from $U$, then
$A_{X\times X,m}[2b]$ is an intermediate extension from $U^2$ for
every $m$.
\end{lemma}
\begin{proof}
Use the external decomposition of Section~\ref{sec:action}.
On a product of adapted strata of dimensions $d_1,d_2$, each shifted
factor has stalk degrees $\le-d_k$ and costalk degrees $\ge-d_k$
for $k=1,2$, with strict inequalities for a boundary factor by
\cite[\S2.7]{dCM}. These bounds add under external product by
K\"unneth. They are strict at every stratum outside $U^2$, since at
least one factor is on the boundary. This proves the claim by the
same characterization of intermediate extension.
\end{proof}

\begin{lemma}\label{lem:translate}
On an analytic open $V\subset B$, translation by a holomorphic section
$s\colon V\to G$ induces the identity of $A_X|_V$ in $D(\gr E|_V)$.
\end{lemma}
\begin{proof}
The exponential on a connected commutative complex Lie group is
surjective, since its image is an open subgroup. Its differential
is invertible everywhere by translation. The relative exponential
$\operatorname{Lie}(G/B)\to G$ is therefore locally biholomorphic,
so near each point of $V$ we can write $s=\exp(\xi)$ for a local
holomorphic section $\xi$ of the Lie algebra bundle. On such an open,
\[
           (x,r)\longmapsto \exp(r\xi(h_X(x)))\cdot x,
                     \qquad 0\le r\le1 ,
\]
is a homotopy over the base from the identity to $t_s$. The prism
homotopy on singular cochains commutes with restriction to smaller
opens. In the sheafified cochain model of \cite[p.~31]{Z} this proves
local equality on $K_X$ after forgetting the action. Perverse
cohomology gives local equality on the underlying $A_X$.
Commutativity of $G$ makes $t_s$ equivariant, so
Lemma~\ref{lem:module} gives local equality as module morphisms.
Equation~\eqref{eq:sheaf} gives global equality on $V$.
\end{proof}

\begin{proof}[Proof of the comparison by translations \eqref{eq:comparison}]\phantomsection\label{proof:compare}
Write $u_\alpha\colon Y_{V_\alpha}\to X_{V_\alpha}$ for the prescribed
local identifications. Their pullbacks on graded modules agree on overlaps
by Lemma~\ref{lem:translate}. Equation~\eqref{eq:sheaf} glues them to a
map $f_U\colon A_X|_U\to A_Y|_U$, and the inverse maps glue as well.
Theorem~\ref{thm:extend}\textup{(ii)} now extends $f_U$ uniquely to an isomorphism
$f$ over $B$.

Write $f_i$ for the components of $f$ and form the underlying map on
$B^2$ given in total degree $m$ by
\begin{equation}\label{eq:external}
                 f^{(2)}_m=\bigoplus_{i+j=m} f_i\boxtimes f_j .
\end{equation}
Over $V_\alpha\times V_\beta$ this is the map induced by
$u_\alpha\times u_\beta$, by functoriality of the external perverse
tower. It is therefore $E^{(2)}$-linear on $U^2$. Indeed the two
action composites of Lemma~\ref{lem:module} agree locally and hence
globally there, since after shifting they are determined by maps
between perverse sheaves. Such maps form a sheaf by the same argument
as \eqref{eq:sheaf}, using perverse orthogonality for negative degrees.

Lemmas~\ref{prop:full} and~\ref{lem:external} show that the shifted
target terms are intermediate extensions from $U^2$. Thus
Lemma~\ref{lem:module} on $B^2$ makes $f^{(2)}$ an $E^{(2)}$-linear
map, and the same applies to the inverse. We need no rank hypothesis
on the product boundary. This matters when a stratum of $B^2\setminus U^2$
has one factor inside $U$, where the top cohomology rank can jump.
Pulling back by $\Delta$ and restricting scalars gives $f_D$.

The difference
\[
      f\overline\mu_X-\overline\mu_Y f_D
                       \ \in\ \Hom_{\Dmod}(D_X,A_Y)
\]
restricts to zero on each $V_\alpha$ by the naturality in
Proposition~\ref{prop:lift}, using the pair $(\alpha,\alpha)$ over
$V_\alpha^2$. Its restriction to $U$ is zero by \eqref{eq:sheaf}.
The two-input injectivity in Theorem~\ref{thm:extend}\textup{(ii)} now kills the
difference on $B$.

Forget the module structures and undo $\mathsf S$. By
\eqref{eq:external}, on the two shifted inputs the comparison is
$f_i[-i]\otimes f_j[-j]$. Hence the equality just proved gives
\[
 f_{i+j}[-i-j]\circ\mu^X_{i,j}
       =\mu^Y_{i,j}\circ(f_i[-i]\otimes f_j[-j])
\]
in $D^b_c(B,\Q)$, where superscripts indicate the two families.
A multiplicative isomorphism preserves the unit by its uniqueness.
Proposition~\ref{prop:algebra} now gives the claimed algebra
isomorphism and the map $\HH^{m-i}(B,f_i)$ in bidegree $(m,i)$
on global cohomology. The local construction respects composition
and is unchanged by translations. Uniqueness in
Theorem~\ref{thm:extend}\textup{(ii)} preserves both properties globally.
\end{proof}

This proof requires equality of equivariant derived morphisms on $U$.
If $U$ contains singular fibers, equality on the ordinary cohomology
of individual fibers would not justify descent. All algebra identities
for $\cR_X$ hold in the ordinary derived category. We make no assertion
about higher coherences.

\begin{proof}[Proof of Theorem~\ref{thm:extend}\textup{(i)}]\phantomsection\label{proof:faithful}
We may shrink $U$ so $\delta_X=\delta_Y=0$. This holds generically
by $\delta$-regularity. Any new boundary fibers have rank-one top
cohomology by smoothness and connectedness. Maps of local systems
on the original $U$ agree if they agree on a dense open, so it
suffices to extend the restriction of a given map.

Fix one family $Z$ and temporarily omit its subscript. The groups
on this open are abelian varieties. Their stabilizers are proper
and affine, hence finite, so each orbit is closed of dimension $g$.
Connectedness makes the action transitive. An orbit map is the
quotient by a finite subgroup and induces a cohomology isomorphism
over $\Q$, independent of the base point by translation. Using
local sections gives identifications
\[
 A_i|_U=\bigwedge^i V,\qquad T|_U\simeq V^\vee .
\]
Use the pairing given by the action in degree one for the second
identification. In the left action convention this incorporates
inversion in the orbit map. Indeed the action pullback on a generator
of $H^1$ is the sum of its two restrictions, one on the group
and one on the fiber. Expanding on exterior powers and taking the
component of group degree one gives contraction. For
$\lambda\in V^\vee$ our convention is
\[
 \iota_\lambda(v_1\wedge\cdots\wedge v_i)=
 \sum_{\ell=1}^i(-1)^{\ell-1}\lambda(v_\ell)
 v_1\wedge\cdots\wedge\widehat v_\ell\wedge\cdots\wedge v_i .
\]
The reindexing
sign of Section~\ref{sec:action} is trivial on ordinary cohomology
terms after shifting, since the generator has $p=i=-1$ in that
formula. On $U^2$ the second contraction sends $x\otimes y$ to
$(-1)^i x\otimes\iota_\lambda y$ for $x$ of exterior degree $i$
and $\lambda$ in the second dual space. Thus any map of first
cohomology local systems intertwines the contractions via its dual.

Since $\cR|_U$ is the shifted exterior algebra, its graded algebra
maps are determined by degree one. By Lemma~\ref{prop:full} the
components of a map on $B$ are determined by restriction. Conversely,
given $f\colon V_X\to V_Y$, intermediate extension produces a unique
underlying map of graded complexes $A_X\to A_Y$ from $\bigwedge^i f$
in each index. Denote it again by $f$. This procedure preserves
composition and gives $f^{(2)},f_D$ as in Section~\ref{sec:main}.
We must prove compatibility with the product.

\smallskip\noindent\emph{Extending the contraction action.}
For each family put
\[
 \widehat T=j_* V^\vee,\qquad \widehat E=\bigwedge\widehat T,\qquad
 \widehat E^{(2)}
   =\bigwedge(\pr_1^*\widehat T\oplus\pr_2^*\widehat T).
\]
Here $j_*$ is ordinary direct image, constructible in this case.
Adjunction gives $T\to\widehat T$. By
Lemmas~\ref{prop:full}, \ref{lem:module} and~\ref{lem:external}
the actions on $U$ and $U^2$ extend uniquely to actions of
$\widehat E$ on $A$ and $\widehat E^{(2)}$ on $A_{Z\times Z}$.
Restriction of scalars recovers the original actions by uniqueness.
Use the diagonal on $\widehat T$ to act on $D_Z$. Writing
$f^\vee$ also for the induced map $\widehat E_Y\to\widehat E_X$,
we obtain
\begin{equation}\label{eq:dualmap}
 f\big(f^\vee(\lambda)\cdot x\big)=\lambda\cdot f(x).
\end{equation}
This denotes an equality of action maps. It follows from
Lemma~\ref{lem:module} by restricting scalars on the source.
The same argument on $B^2$ followed by diagonal pullback gives
\eqref{eq:dualmap} for $f_D$. Thus these are morphisms in the
respective derived module categories.

\smallskip\noindent\emph{Testing a product within one family.}
For any endomorphism $\tau$ of $\widehat T_Z$ write $D_Z^\tau$
for the source with action $\lambda\cdot_\tau x=(\bigwedge\tau)(\lambda)\cdot x$.
Restriction to $U$ is bijective on
\begin{equation}\label{eq:twistedhom}
 \Hom_{D(\gr\widehat E_Z)}(D_Z^\tau,A_Z).
\end{equation}
To see this, refine the strata for $\widehat T_Z$. On each target
costalk $W^v\ne0$, the image of $\widetilde L$ in $\widehat T_{Z,y}$
is a copy of $\widetilde L$. Indeed the original action factors
through this map and a nonzero free exterior module is faithful.
The freeness and invariant-degree bound of \eqref{eq:socle} persist.
Thus the calculation of \eqref{eq:koszul} applies with the quotient
of $\widehat T_{Z,y}$ by this copy of $\widetilde L$. No bound on
the dimension of that quotient was used. For the source, the argument
uses only the filtration by internal degrees and \eqref{eq:source},
both unchanged by $\tau$. Consequently \eqref{eq:critical} and
the two-sided argument for \eqref{eq:two} apply. Localization gives
the assertion about \eqref{eq:twistedhom}.

For $\tau=\id$ this extends the exterior multiplication on $U$
to a $\widehat E_Z$-linear map. Its restriction of scalars to $E_Z$
equals $\overline\mu_Z$ by the injectivity already proved, since
both restrict to cup product. We henceforth use this lift. For an
endomorphism $a$ of $V_Z$, the maps
$a\overline\mu_Z$ and $\overline\mu_Z a_D$ both belong to
\eqref{eq:twistedhom} with $\tau=j_*a^\vee$, by \eqref{eq:dualmap}.
They agree on $U$ by exterior multiplication, hence everywhere.
On $U$ equality of the underlying maps suffices because all terms
are ordinary graded sheaves.

\smallskip\noindent\emph{Passing between families.}
The local systems $V_X,V_Y$ are semisimple by the decomposition
theorem for the smooth projective maps over $U$
\cite[Theorem~1.6.1]{dCM}. Indeed, a sub-local system shifted by
$[b]$ is a perverse subobject, and a splitting shifts back to a
map of local systems. Splitting the kernel and image of $f$
therefore gives $h\colon V_Y\to V_X$ with $fhf=f$.
Use the same notation for its graded extension. Compare
\[
 h\overline\mu_Y f_D,\qquad (hf)\overline\mu_X .
\]
By \eqref{eq:dualmap} these are maps in \eqref{eq:twistedhom} for $Z=X$
and $\tau=j_*(hf)^\vee$. Indeed a target generator $\lambda$
acts on $D_X$ through $f^\vee h^\vee\lambda$. The two maps agree
on $U$ and thus on $B$. Before composing with $f$, restrict scalars
along $f^\vee\colon\widehat E_Y\to\widehat E_X$. The action on the
source is now through $f^\vee h^\vee f^\vee=f^\vee$.
Functoriality on $B^2$ gives $(fh)_D f_D=f_D$ after diagonal pullback.
The endomorphism case for $fh$ on $Y$ therefore yields
\[
 f\overline\mu_X=(fh)\overline\mu_Y f_D
       =\overline\mu_Y(fh)_D f_D=\overline\mu_Y f_D .
\]
Undoing the shifts gives multiplicativity for \eqref{eq:alg}.
The index-zero map preserves the unit by intermediate extension
of the identity on $\Q_U$. This proves \eqref{eq:faithful}.
\end{proof}

\section{Boundary kernels and the Hesse pencil}\label{sec:hodge}

We now complete the proof of Theorem~\ref{thm:extend}\textup{(ii)} without rank assumptions. The inequality
\eqref{eq:critical} permits a nonzero local group in degree one when
$c=\delta$. We show that the connecting map in \eqref{eq:les}
vanishes for $q=s=0$. Until the end of the proof we use Zariski opens and
the Hodge notation of \eqref{eq:edge}.

We use the enhanced six operations for mixed Hodge modules and their
rational realization \cite[\S3.2 and Theorem 4.1]{T1},
\cite[Propositions 3.6, 3.16, 3.21 and Corollaries 3.23--3.24]{T2}.
Ordinary and perverse truncations are detected by rational realization.
For a variation $V$ write
$\Gr^W_\ell V=W_\ell V/W_{\ell-1}V$ and
$\Gr^W V=\bigoplus_\ell\Gr^W_\ell V$. The bound $\wt V\le m$ means
$\Gr^W_\ell V=0$ for $\ell>m$ on each fiber, and similarly for
$\wt V\ge m$. A variation of weight
$w$ on a smooth $d$-fold has weight $w+d$ after perverse shift $[d]$.
We write $\Q$ also for the constant Hodge complex. Properness and
smoothness of the total space give $K_Z$ pure of weight zero and
$A_{Z,i}$ pure of weight $i$. With $\mathbb D_B$ now using the Hodge dualizing complex $\Q_B(b)[2b]$, we have
\begin{equation}\label{eq:dual}
 \mathbb D_B A_{Z,j}\simeq A_{Z,2g-j}[2b](b+g).
\end{equation}
This follows by taking perverse cohomology of the self-duality of
$K_Z$ with shift $2(b+g)$ and twist $b+g$.

\begin{lemma}\label{lem:hodgeaction}
The graded modules $A_Z$ and $D$ used in Theorem~\ref{thm:extend}\textup{(ii)}
lift to modules in graded Hodge complexes with their indicated underlying
terms. Their Betti realizations agree with the modules in Section~\ref{sec:action}.
\end{lemma}
\begin{proof}
Let $C=R\pi_!\Q_G(g)[2g]$. On $G\times_B Z$ use the automorphism
$(t,z)\mapsto(t,t^{-1}z)$ over $G$. Proper base change for $h_Z$
identifies its pullback on cohomology with an endomorphism of
$\pi^*K_Z$. After twist and shift this gives
\[
 C\otimes K_Z\simeq R\pi_!\pi^!K_Z
      \longrightarrow R\pi_!\pi^!K_Z\xrightarrow{\mathrm{tr}} K_Z.
\]
The tensor of ordinary $\tau_{\le l} C$ and
$\ptau_{\le b+i} K_Z$ has perverse upper bound $b+i+l$, by the
ordinary support inequalities. Truncation adjunction therefore gives a
map of towers in both indices. Take graded pieces at $l=-1$ and $i$,
then undo their shifts using the ordered tensor convention of
Section~\ref{sec:action}. This gives the morphism
\begin{equation}\label{eq:action}
                      T\otimes A_{Z,i}\longrightarrow A_{Z,i-1}.
\end{equation}

We check its rational realization carefully. Near $y$, each integral
period of $G_y$ extends to an analytic period. The oriented loop over a
small open $O$ gives $\Q_O[1]\to C|_O$ by trace for its proper map to
$G|_O$, as in \cite[p.~31]{Z}. This factors through $\tau_{\le-1}C$
and gives the period in $T$. Composing before passage to graded pieces
gives a map $K_Z[1]\to K_Z$ on $O$. Identify the oriented circle
with $\mathbb R/\mathbb Z$. For a period $\lambda$ the fiber map is
\[
 H^m(Z_y)\xrightarrow{a_\lambda^*} H^m(S^1\times Z_y)
 \xrightarrow{\int_{S^1}\otimes\id} H^{m-1}(Z_y),\qquad
 a_\lambda(t,z)=\exp(-t\lambda)\cdot z .
\]
The circle is the first factor. Evaluation against its fundamental
class and then the test chain agrees with the chain convention of
\cite[p.~31]{Z} because $\sigma_1=1$. Thus the two maps agree on
ordinary cohomology of $Z_y$. Both preserve the perverse tower with
index lowered by one. Restricting a decomposition splitting to $y$
gives degeneration for this tower, with canonical quotients
\[
 \Gr_i^P H^m(Z_y)=\cH^{m-i}(A_{Z,i})_y,\qquad
 P_i H^m(Z_y)=\operatorname{im}\big\{
 \cH^m(\ptau_{\le b+i} K_Z)_y\to H^m(Z_y)\big\}.
\]
Hence the maps on the indicated quotients agree. Periods span $T_y$,
which proves equality on ordinary stalk cohomology of \eqref{eq:action}.

For clarity, this stalk test works here because the target shifted
by $[b]$ is semisimple perverse and the source shifted by $[b]$ is
perversely $\le0$. Project a nonzero difference to a simple target on
which it is nonzero. Its perverse degree-zero map is surjective.
The cone is perversely $\le-1$, so on an adapted dense stratum of
dimension $d$ in the support of that simple target the map on ordinary
$\cH^{-d}$ is surjective. This contradicts the stalk test.

For any tensor power of $T$ tensored with $A_{Z,i}[b]$ the same
perverse upper bound holds. Maps to $A_{Z,j}[b]$ form a discrete
mapping space and are detected by rational realization, by passage to
$\pH^0$ and faithfulness on the heart. Hence the exterior relations
hold in Hodge complexes. To see coherence, use the same argument with
any string of exterior powers preceding $A_{Z,i}[b]$. All the operation
spaces for the module identities are discrete, so the identities in the
homotopy category supply the coherent action uniquely. The algebra
$E$ itself is formed in the ordinary heart, with tensor exact there
as can be checked by realization. The same discreteness identifies
the realized module with the original one. Apply this construction on
$B^r$ before diagonal pullback and restriction of scalars to obtain
$D$. The diagonal map on $T$ is the usual diagonal of Hodge complexes.
The empty input uses the augmentation.
\end{proof}

For the structure map $a_V\colon V\to\mathrm{pt}$ of a Zariski open, use the modules of Lemma~\ref{lem:hodgeaction} to form
\begin{equation*}
 Ra_{V*} R\cHom_{E|_V,0}(D|_V,A_Y|_V)\,.
\end{equation*}
The subscript $0$ selects internal degree zero. Its degree-$q$ cohomology gives a mixed Hodge structure on the full Betti group $\cE^q(V)$, without requiring the individual maps to preserve Hodge filtrations. Indeed, for modules $P,Q$ of finite internal range, the normalized bar calculation in cosimplicial degree $l\ge0$ uses
\begin{equation}\label{eq:bar}
 \bigoplus_j R\cHom\big((I^{\otimes l}\otimes P)_j,Q_j\big),
 \qquad I=\ker(E\to\Q)=\bigoplus_{q>0} E_{-q}.
\end{equation}
Indeed the free module resolution has a leftmost extra $E$ which is
removed by adjunction. Its augmentation is split after forgetting the
action by inserting the unit. Passing to normalized terms removes the
units in the remaining factors. For $l>\max\{i:P_i\ne0\}-
\min\{j:Q_j\ne0\}$ the normalized terms vanish, since each remaining
factor lowers internal degree. The totalization thus uses only finite
limits, also for bounded complexes on a stratum. This constructs the
desired complex in the enhancement and realization computes the usual
derived module Hom. Empty ranges give the zero complex.

For a closed stratum $\iota$ in the open currently under consideration,
the closed-open triangle of $A_Y$ is a triangle of modules, with action
on $\iota^! A_Y$ induced by the projection morphism
$\iota^* E\otimes\iota^! A_Y\to\iota^!(E\otimes A_Y)$.
Adjunction term by term in \eqref{eq:bar} gives the local groups
\begin{equation}\label{eq:hodgelocal}
 L^q(\Sigma):=L^q_0(\Sigma)=
 \Hom_{D(\gr\iota^*E)}(\iota^*D,\iota^! A_Y[q])
\end{equation}
and the sequence \eqref{eq:les} for $s=0$ in mixed Hodge structures.
Ordinary
truncations on the stratum also respect the module structures, since
tensor with $\iota^*E$ is ordinary exact. These observations give
compatible weights for the finite filtrations used next.

\paragraph{Weights on a stratum.}\label{sec:kernel}
Fix a stratum~$\Sigma$. We now use the fiber notation of Section~\ref{sec:action} for the corresponding local systems.
Write $D_m^u=\cH^u\iota^*D_m$ and $W^v_j=\cH^v\iota^!A_{Y,j}$, and
omit the internal subscripts for the graded systems. We use $W^v$ for
a costalk system and $W_\bullet$ for the weight filtration. After
stratification all systems here underlie admissible variations. The
weights and the degree bounds are
\begin{align}
 &\wt D_m^u\le m+u,\qquad \wt W^v_j\ge j+v, \label{eq:wt}\\
 &D_m^u\ne0\ \Longrightarrow\ u\le m,\qquad
 W^v_j\ne0\ \Longrightarrow\
 v\ge c,\quad 2c-v\le j\le 2g-2c+v . \label{eq:bounds}
\end{align}
For \eqref{eq:wt} use pullback and tensor for upper bounds and
exceptional pullback for lower bounds. The shifts by the stratum
dimension cancel on passing to variations. For \eqref{eq:bounds}
apply Lemma~\ref{lem:stalk} to the factors of $D$ and use K\"unneth and the costalk bounds~\eqref{eq:costalk} for the target.
In particular
\begin{equation}\label{eq:extreme}
 D_m^m=\bigoplus_{\sum i_\ell=m}\bigotimes_\ell C_{X_\ell,i_\ell},
 \qquad C_{Z,i}=0\ \text{for }i>c .
\end{equation}
The latter assertion is the perverse stalk inequality. Relative hard
Lefschetz identifies $A_{Z,i}$ with $A_{Z,2g-i}(g-i)$, using the inverse
map when necessary. Thus $C_{Z,i}$ at each point is a summand of
$H^{2g}(Z_y)(g-i)$ by decomposition in Hodge modules. Top cohomology
is spanned dually by fundamental classes of top components. Hence
$C_{Z,i}$ is pure of type $(i,i)$.

\begin{lemma}\label{lem:koszul}
On $\Sigma$ consider the local system of module Ext in cohomological degree $n$ and internal degree zero from $D_m^u$, concentrated in internal degree $m$ with action through the augmentation, to $W^v$. It vanishes unless
\[
 n\ge0,\qquad m-n\le v-2\epsilon .
\]
It has weights at least $n-u+v$. If $\epsilon=0$, $u=m$ and $v=m-n$,
it is canonically
\begin{equation}\label{eq:ext0}
 \cHom\big(\Sym^n R\otimes D_m^m,\,
          C_{Y,2c-v}^{\vee}(-g-c)\otimes\det L\big)
\end{equation}
of type $(0,0)$, with out-of-range indices interpreted as zero.
\end{lemma}
\begin{proof}
The homology sequence of the connected affine part and abelian quotient
identifies $\Gr^W T=R\oplus L$ with weights $-2,-1$. Indeed the affine
part has the homology in degree one of its torus, of type $(-1,-1)$,
and $\pi_2$ of the abelian quotient is zero. The identifications are
functorial, or one can define the systems by the weight filtration.

For $n\ge0$ the Koszul resolution of $D_m^u$ has free left
$E$-module term $E\otimes\Sym^n T\otimes D_m^u$ with generators
in internal degree $m-n$. Suppressing the last factor, its
differential is
\[
 d(e\otimes x_1\cdots x_n)=
 \sum_{i=1}^n e x_i\otimes x_1\cdots\widehat x_i\cdots x_n .
\]
Here $e x_i=e\wedge x_i$ and a hat omits a factor.
The formula is functorial and $d^2=0$ by anticommutation.
For exactness, choose a basis $t_j$ of a fiber of $T$.
Let $R_j$ be right exterior multiplication by $t_j$ and
$I_j$ contraction by the dual basis vector with signs counted from
the right, so $I_j R_k+R_k I_j=\delta_{jk}\id$.
Writing $h=\sum_j I_j\otimes(t_j\,{-})$ with symmetric multiplication
on the second factor, we get
$dh+hd=(p+n)\id$ on $\bigwedge^pT\otimes\Sym^n T$.
This contracts the resolution in every positive total degree
after division by $p+n$.

The comparison with \eqref{eq:bar} sends $x_1\cdots x_n$ to
$\sum_{\sigma\in S_n}x_{\sigma(1)}\otimes\cdots\otimes x_{\sigma(n)}$
in the normalized bar resolution. There is no factor $1/n!$.
Adjacent exterior products cancel and the first bar face gives
exactly $d$. Both resolutions are free fiberwise and the comparison
induces the identity on the augmentation. The internal Hom between
variations is the ordinary dual tensor on the stratum, so this
comparison is a quasi-isomorphism on the resulting Hom complexes
by the fiber test.

Take $\Gr^W$ of this calculation. Strictness identifies its cohomology
with the weight graded of the desired Ext. We claim that
$F=\Gr^W W^v$ is free fiberwise over $\bigwedge L$.
By \cite[pp.~33--34]{Z}, as recalled in Section~\ref{sec:action}, $W^v_y$
is free over the exterior algebra on any rational lift of $L_y$ into
$T_y$. At a point split the underlying weight-filtered vector spaces
tensor-functorially by \cite[Lemma 4.4]{CH}. This identifies the graded
action with the original action for such a lift. This argument uses
no splitting of variations. In particular the system $F^L$ killed by
$L$ satisfies
\begin{equation}\label{eq:soc}
 (F^L)_j=0\quad(j>v-2\epsilon).
\end{equation}
Indeed in each free summand the annihilator has internal degree $2a$
below the generator, and the upper bound in \eqref{eq:bounds} applies.

The $R$ and $L$ parts of the differential anticommute by the
exterior relations. In the resulting double complex compute first
in the $L$ directions.
Freeness over the finite Frobenius algebra $\bigwedge L$ leaves only
its invariants in degree zero. The remaining complex in degree $n$ is
\begin{equation}\label{eq:residual}
 \cHom\big(\Sym^n R\otimes\Gr^W D_m^u,\,(F^L)_{m-n}\big).
\end{equation}
The bound \eqref{eq:soc} gives the vanishing, and its weight is at least
$(m-n+v)-(m+u-2n)=n-u+v$. This proves the inequalities for Ext.

In the extremal case $j=m-n=v$ and $2g-2c+v=v+2a$.
Exterior multiplication gives a canonical isomorphism
\[
 \det L\otimes F_{v+2a}\longrightarrow (F^L)_v .
\]
There is no higher generator, so this follows on each free summand.
By \eqref{eq:dual} on the smooth stratum of dimension $b-c$ one has
\[
 W^v_{v+2a}
   =(\cH^{2c-v}\iota^* A_{Y,2g-v-2a})^\vee(-g-c)
   = C_{Y,2c-v}^{\vee}(-g-c).
\]
Thus the term in \eqref{eq:residual} has type $(0,0)$ by
\eqref{eq:extreme} and $\det L$ of type $(-a,-a)$. Its predecessor
vanishes by \eqref{eq:soc}. Its successor has weights at least one.
The outgoing differential vanishes by strictness. The resulting Ext
is pure of weight zero and hence canonically its own weight graded.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:extend}\textup{(ii)}]\phantomsection\label{proof:boundary}
Truncate $\iota^*D$ and $\iota^!A_Y$ in ordinary degrees $u,v$.
Filter $D^u$ by the submodules of internal degrees $\le m$.
Their successive quotients have trivial action by the augmentation
ideal. For each pair of resulting pieces, local-to-global gives
$H^p$ of the Ext variation of Lemma~\ref{lem:koszul}, in total degree
\begin{equation}\label{eq:q}
 q=p+n-u+v\ \ge\ p+(m-u)+2\epsilon .
\end{equation}
Ordinary direct image to a point gives weights at least
$p+n-u+v=q$, including for nonproper $\Sigma$. All terms have
$q\ge0$. Equality forces $p=0$, $u=m$, $\epsilon=0$ and $v=m-n$.
The degree-zero terms are pure of type $(0,0)$, since global sections
of the variation in \eqref{eq:ext0} inject by evaluation into one fiber.
There are no incoming differentials from negative degree and every
outgoing differential from degree zero has target of weights at least
one. The same reasoning applies at each of the finite truncation and
internal filtrations, using their exact sequences of mixed Hodge
structures. We conclude
\[
 L^{<0}(\Sigma)=0,\qquad
 L^0(\Sigma)\ \text{pure of type }(0,0),\qquad
 \wt L^1(\Sigma)\ge1 .
\]
The graded terms of $L^0$ are exactly those in \eqref{eq:kernel} for
$\Sigma$, by setting $k=2c-v$.

Build $U$ from the empty open by adjoining one stratum at a time,
closed in the enlarged open, and then build $B$ from $U$ in the same
way. At each step $V'=V\smallsetminus\Sigma$ the localization sequence
contains
\[
 \cE^{-1}(V')\longrightarrow L^0(\Sigma)\longrightarrow\cE^0(V)
 \longrightarrow\cE^0(V')\longrightarrow L^1(\Sigma).
\]
Inductively the first term vanishes, and $\cE^0(V')$ is pure of
type $(0,0)$, so the last arrow vanishes. This proves the same assertions
for $V$ and gives a short exact sequence at each step. Concatenating
the resulting filtrations proves the theorem.
\end{proof}

\paragraph{The Hesse pencil.}\label{sec:hesse}

We give an example with $c=\delta=1$ where a comparison is the identity
on the smooth locus and fails to preserve products globally. It also
shows that the restriction map for two inputs can have a kernel.

\begin{proposition}\label{prop:hesse}
There is a fibration satisfying \eqref{eq:hyp} over a curve with an
$E$-linear graded automorphism of $A_X$ that restricts to the identity
over the smooth locus. Its external square is equivariant over $B^2$,
but its action on $R_X$ is not multiplicative.
\end{proposition}

\begin{proof}
Consider the Hesse pencil over $B=\mathbb P^1$, with affine parameter
$\lambda$ and fibers
\[
 C_\lambda=\{x^3+y^3+z^3=3\lambda xyz\},\qquad C_\infty=\{xyz=0\}.
\]
Write $h\colon X\to B$ for the incidence surface with its projection.
The nine base points are transverse intersections of the two generating
cubics, so $X$ is the smooth blowup of the plane at those points.
The singular fibers are four triangles, at $\infty$ and at $\lambda^3=1$
\cite[\S2, (9)--(10)]{AD}. Let $U$ be their complement in the base.
The flex $o=[0:1:-1]$ gives the origin on the smooth cubics.
For a primitive cube root $\zeta$ of unity put
\[
 \rho[x:y:z]=[y:z:x],\qquad
 \tau[x:y:z]=[x:\zeta y:\zeta^2z],\qquad
 \sigma[x:y:z]=[x:z:y].
\]
On smooth fibers $\rho$ and $\tau$ are translations by points of order
three \cite[(15) and the following paragraph]{AD}. The involution
$\sigma$ is inversion, as the line through $o$ and a general point also
contains its image by $\sigma$.

Inside the relative smooth locus take the open subscheme $G$ which
keeps just the component containing $o$ at each triangle. We verify
that addition extends to $G\times_B X$. At the triangle at infinity
$\rho$ cycles the three lines. At each finite triangle $\tau$ does so,
as is seen from the three factors
$x+\zeta^j y+\lambda\zeta^{-j}z$ for $j=0,1,2$. In either case $\sigma$
fixes the line through $o$ and exchanges the other two.

For $P$ on the smooth part of the identity line and $Q$ anywhere on
the triangle, take a power $\alpha$ of the indicated cycle moving $Q$
off the identity line. This is possible even at a vertex. The line
through $P$ and $\alpha Q$ has distinct marked points and is not a
component. On a neighborhood of the pair, let $R$ be the residual
intersection of this line with the cubic. This varies regularly, since
in line coordinates taking the two marked points to the coordinate
points, the cubic restricts to $uv(au+bv)$ with $(a,b)\ne(0,0)$.
The formula
\[
                         P+Q=\alpha^{-1}\sigma(R)
\]
agrees with addition on smooth fibers by the chord law and the
translation property of $\alpha$. These formulas glue by density and
separatedness. Indeed $G$ is smooth over $B$ and $X$ is flat over $B$,
so the domains are reduced with dense preimage of $U$. For $P,Q$ on
the smooth part of the identity line, $\alpha Q$ is on a second line
and $R$ on the third, both away from the vertices. The formula then
returns to the smooth part of the identity line. Thus addition restricts
to $G$, with inverse $\sigma$. The group and action identities follow
by density on the relevant fiber products. Likewise $\rho$ commutes
with the action. The special group fibers are copies of the multiplicative
group, so all their stabilizers are affine. The smooth elliptic fibers
have trivial stabilizers. This verifies \eqref{eq:hyp}, with equality
$c=\delta$ at each excluded point. A triangle has three irreducible
components, so its $H^2$ has dimension three and the rank-one condition
in~\eqref{eq:rank} fails.

Let $r$ denote pullback by $\rho$ on the graded object. By functoriality
it is $E$-linear. Put
\[
              \Pi=\tfrac13(\id+r+r^2),\qquad f=2\id-\Pi .
\]
Here $\Pi^2=\Pi$ and $f^{-1}=(\id+\Pi)/2$. The external square of $f$ is a
linear combination of pullbacks by products of powers of $\rho$, hence
is equivariant. Over $U$ the action of $r$ on the fiber cohomology
local systems is the identity. Thus $f$ and its external square restrict
to the identity on $U$ and $U^2$, respectively, also as module maps
by Lemma~\ref{lem:module}.

Let $L_1,L_2,L_3$ denote the components of $C_\infty$ on $X$, in cyclic
order, and $w=[L_1]-[L_2]\in H^2(X)$. Each pair of distinct components
meets once, and the full fiber has zero intersection with each component.
Hence $L_i^2=-2$ and
\[
                       \int_X w^2=-2-2-2=-6 .
\]
We check that this number survives passage to the graded ring.
Here $b=g=1$. The perverse sheaf $A_{X,0}[1]$ has no point summand by
Lemma~\ref{lem:stalk}, since such a summand would contribute ordinary
stalk degree one to $A_{X,0}$. Its restriction to $U$ is $\Q_U[1]$.
Thus $A_{X,0}\simeq\Q_B$ and $A_{X,2}\simeq\Q_B$ by relative hard
Lefschetz. The top quotient of $H^2(X)$ is $H^0(B,A_{X,2})$, detected
by restriction to a smooth fiber by \eqref{eq:graded}. Therefore
$w\in P_1H^2(X)$. Likewise $R_X^{4,2}=H^2(B,A_{X,2})$ is one-dimensional
and accounts for all of $H^4(X)$. In particular $[w]_1^2\ne0$.

The average of the three translates of $w$ is zero, whereas every
translate fixes $H^4(X)$. Consequently
\[
                   f([w]_1)^2=4[w]_1^2\ne f([w]_1^2).
\]
If $f_D$ denotes the induced diagonal pullback of the external square,
then $f\overline\mu_X-\overline\mu_X f_D$ is a nonzero morphism
$D_X\to A_X$ restricting to zero on $U$. This also gives two different
products on the same graded cohomology space by transporting the cup
product through $f$.
\end{proof}

The automorphism here is a linear combination of pullbacks. Each
individual translation preserves cup product. The example concerns
uniqueness from an open set for an equivariant comparison, with no
claim that a geometric isomorphism can fail to preserve cup product.

\begin{example}[Dimension of the kernel]\label{ex:dimension}
Apply Theorem~\ref{thm:extend}\textup{(ii)} to the pencil of
Proposition~\ref{prop:hesse} with $U$ the smooth locus. At each
of four triangles $c=\delta=g=1$, $L=0$ and $\dim R=1$.
At such a point $y$ put $e_i=\dim(C_{X,i})_y$. Then $e_0=1$ by the constant summand of $A_{X,0}$, and $3=e_0+e_1$ by Lefschetz reflection and~\eqref{eq:extreme}. Put $m=\sum_{\ell=1}^r i_\ell$. In~\eqref{eq:kernel} each allowed triple $(m,k,n)$ contributes $\binom{r}{m}2^m e_k$ per triangle, since $n=m+k-2\ge0$ and all $i_\ell,k$ lie in $\{0,1\}$. For $r=1$ only $(1,1,0)$ occurs, giving $4$ per triangle and $16$ in total. For $r=2$ the triples $(1,1,0),(2,0,0),(2,1,1)$ contribute $8,4,8$, respectively, giving $80$ in total.
This counts equivariant morphisms, without imposing algebra laws.
\end{example}

\section{Sheaves on del Pezzo surfaces}\label{sec:geometry}

Fix admissible pairs $\alpha=(H,\chi)$ and $\alpha'=(H',\chi')$.
We apply the geometric results of \cite[\S\S1.1, 2.1]{Z} separately
to each pair. We give the details for $h_\alpha$, with
$d=H\cdot\beta$. The same arguments for $h_{\alpha'}$ use
$d'=H'\cdot\beta$ and $\chi'$ throughout. Besides $B^\sm$ we will use
the open set
\[
    U=B^{\rm int}=\{y\in|\beta| : C_y\text{ is integral}\},
\]
where $C_y$ denotes the corresponding divisor. This is open by openness
of geometric integrality in the flat projective family of divisors.
Equivalently, the complement is the finite union of the images of
$|\beta_1|\times|\beta_2|\to|\beta|$ under addition for decompositions
$\beta=\beta_1+\beta_2$ into nonzero effective classes. Finiteness follows
from bounded $H$-degree and $\Pic^0(S)=0$ as in \cite[p.~10]{Z}.

Write $r=-K_S\cdot\beta$. The dimensions are
\[
 b=(\beta^2+r)/2,\qquad g=1+(\beta^2-r)/2,\qquad
 \dim M_\alpha=b+g=\beta^2+1 .
\]
We recall the inputs of \cite[\S\S1.1, 2.1]{Z}. The first equality follows
from Riemann--Roch and Kodaira vanishing. Coprimality rules out equality
of slopes for a proper subsheaf of smaller positive $H$-degree, and a
proper subsheaf of the same degree has a nonzero finite length quotient.
Thus the semistable moduli space is stable and projective. A nonzero
map $F\to F(K_S)$ would have an image of slope at least $\chi/d$ as a
quotient of $F$. Twisting the image by $-K_S$ strictly increases its
slope and embeds it into $F$, a contradiction. By Serre duality the
obstruction group $\Ext^2_S(F,F)$ vanishes. Simplicity and the Euler
pairing $\chi(F,F)=-\beta^2$ give smoothness and the asserted dimension.

The locus $B^\sm$ of smooth members of $|\beta|$ is dense, including for the anticanonical pencil
on a degree-one surface \cite[\S2.1, p.~9]{Z}. Over it the family is the
relative Picard variety of degree $\chi+g-1$. In particular $h_\alpha$ is surjective
by properness. Each fiber $X_{\alpha,y}=h_\alpha^{-1}(y)$ has pure dimension $g$.
Indeed the stack over a fixed divisor has dimension at most $g-1$ by
\cite[Corollary~1.3]{Y}, since $K_S$ has negative degree on every
component. Passing from stable sheaves to their coarse space adds one
dimension for scalar automorphisms. Conversely $b$ local equations cut out
the fiber in the smooth space $M_\alpha$.

If $g=0$, the map is finite and generically an isomorphism. Every component
dominates $B$ by the dimension formula, so $M_\alpha$ is irreducible. Normality
of $B$ gives $M_\alpha\simeq B$ and only index zero occurs.
Thus $\cR_\alpha=\Q_B$ with its usual product, which proves the
coprime algebra comparison for $g=0$. In this case one may use
the trivial group scheme over $B$ in Theorem~\ref{thm:extend}\textup{(i)}.
For the Picard action and the next two proofs assume $g\ge1$.

\paragraph{The Picard action.}
Write the divisor corresponding to $y\in B$ as
$C_y=\sum_{\nu=1}^\ell m_\nu C_\nu$ with distinct integral components
and $m_\nu\ge1$. Let $g_\nu$ be the genus of the normalization of $C_\nu$
and put $r_\nu=-K_S\cdot C_\nu$. Let $\pi\colon J\to B$ be the relative
Picard group of line bundles of degree zero on every component. By
\cite[Lemma~2.1 and (2.1)]{Z}, $J$ is a smooth separated commutative
group scheme of finite type with connected fibers of dimension $g$.
Tensor product acts on $M_\alpha$ over $B$ with affine stabilizers. For
$J_y=\pi^{-1}(y)$ let $J_y^{\rm aff}$ denote its largest connected affine
subgroup. Pullback to the normalizations gives
\[
  a_y:=\dim(J_y/J_y^{\rm aff})=\sum_{\nu=1}^{\ell}g_\nu .
\]
The multidegree condition preserves the Euler characteristic of every
subsheaf, so the action preserves slopes separately for $H$ and $H'$.
The group $J$ is determined by the universal curve.

Choose a finite stratification into smooth connected locally closed strata
$\Sigma$ on which the component classes, multiplicities and genera are
constant up to reordering. We refine it for constructibility, keeping
$B^\sm$ as the open stratum.
For $G=J$ the key geometric inequality is \cite[(2.2)]{Z},
\begin{equation}\label{eq:codim}
 \epsilon_\Sigma\ \ge\ \ell-1+\sum_{\nu=1}^{\ell}(m_\nu-1)r_\nu\ \ge\ 0 .
\end{equation}
Indeed the family of each integral component has dimension at most
$g_\nu+r_\nu-1$ by the equigeneric bound of
\cite[Corollary~4.2]{MS} as applied in \cite[proof of Proposition~2.2]{Z}.
Summing and using $b-g=r-1$ and $r=\sum_\nu m_\nu r_\nu$ gives the formula.
All $r_\nu$ are positive, so equality $\epsilon_\Sigma=0$ forces $C_y$ to be integral.
It need not be smooth.
Thus the boundary of $U$ is strict.

\begin{lemma}\label{lem:integraltop}
For every $y\in B^{\rm int}$ and admissible pair $\alpha$,
$\dim H^{2g}(X_{\alpha,y},\Q)=1$.
\end{lemma}
\begin{proof}
For integral $C_y$, the fiber parametrizes rank-one torsion-free sheaves
on $C_y$. Indeed the Fitting ideal annihilates the sheaf, its generic
length is one, and purity excludes torsion on the curve. Conversely any
such sheaf is stable for every ample polarization since a proper nonzero subsheaf has finite nonzero
colength. In particular these sheaves are locally free at every smooth point of
the curve.
Every integral $C_y$ is locally planar, being a divisor on a
smooth surface. Its compactified Jacobian is irreducible by
\cite[Theorem~2.3(ii) and Remark~2.7(i)]{MRV}. In particular the fiber
is irreducible, since pushforward from the curve gives a surjection
from this compactified Jacobian onto the fiber. Thus its top rational
cohomology is one-dimensional.
\end{proof}

\begin{proof}[First proof of Theorem~\ref{thm:main}'s coprime comparison via integral curves]\leavevmode\phantomsection\label{proof:integral}
For $g\ge1$ we apply the comparison by translations~\eqref{eq:comparison} with $U=B^{\rm int}$.
Let $\mathcal C\to U$ be the universal curve over the integral locus.
Its relative smooth locus is smooth and surjective over $U$. By
\cite[Tag \taglink{055U}]{Stacks} we can choose a section $p$ through
that locus \'etale locally. Its image is closed in the separated family
and is a relative Cartier divisor, by
\cite[Tags \taglink{024T} and \taglink{0B9D}]{Stacks} applied to
the section and the smooth locus, respectively. Outside its image
the divisor is empty. Shrinking analytically turns these \'etale
neighborhoods into local sections on opens $V\subset U$.

Take $X=M_\alpha$ and $Y=M_{\alpha'}$. Over such a $V$ put
\begin{equation}\label{eq:twist}
 u_p\colon Y_V\longrightarrow X_V,\qquad
    F\longmapsto F\otimes_{\mathcal O_{\mathcal C}}
                    \mathcal O_{\mathcal C}((\chi-\chi')p).
\end{equation}
Here the sheaf is viewed on its Fitting curve and pushed back to $S$
after tensoring. A single positive twist increases the Euler
characteristic by one, by the length-one quotient at $p$.
Negative twists give the inverse changes. On families the zeroth
Fitting ideal annihilates the universal sheaf, and tensoring on the
relative divisor by an invertible sheaf is locally an isomorphism of
the underlying modules. It therefore preserves flatness and Fitting
ideals, commutes with base change and respects twists from the base.
This gives a map of the stable moduli spaces, using the universal
families of \cite[\S1.1]{Z}, with inverse given by the opposite twist.
It commutes with $J$.
Since stability over an integral curve is independent of the
polarization, this construction requires only the two stated
coprimality conditions.

For two sections $p,q$ the difference of the identifications is
translation by the section of $J$ represented by
$\mathcal O_{\mathcal C}((\chi-\chi')(p-q))$. Thus
the comparison by translations~\eqref{eq:comparison} gives the isomorphisms $\Psi_{\alpha,\alpha'}$ and $\Phi_{\alpha,\alpha'}$. On a
common refinement we can use the same section for any three admissible
pairs. Addition of the exponents in \eqref{eq:twist}
gives the composition and identity laws.

It remains to characterize the comparison using smooth curves alone.
All strata outside $B^\sm$ with $\epsilon_\Sigma=0$ parametrize
integral curves by \eqref{eq:codim}. Thus Lemma~\ref{lem:integraltop}
applies on these strata and on $B^\sm$. Lemma~\ref{prop:full} with
open set $B^\sm$ shows that the perverse sheaves for both
pairs are intermediate extensions from $B^\sm$.
The maps already constructed are the unique extensions of the
translation maps there.
\end{proof}

One can instead take $U=B^\sm$ in the comparison by translations~\eqref{eq:comparison}.
Indeed \eqref{eq:codim} and Lemma~\ref{lem:integraltop} verify
\eqref{eq:rank} for both families. On this open the relative Picard
varieties are locally identified by tensoring with the line bundle
of $(\chi-\chi')p$ for any local section of the smooth curve family.
The differences are translations by sections of $J$. The comparison
by translations~\eqref{eq:comparison}
gives \eqref{eq:main} directly, and Lemma~\ref{prop:full} gives its
characterization. This argument needs no local tensor identification
over singular curves.

There is also an independent proof starting on $B^\sm$. At singular integral curves one can have $c=\delta$. We obtain existence by intermediate extension on $B$ and $B^2$, and use only the \hyperref[prop:weak]{one-sided injectivity of Section~\ref*{sec:action}} to recognize the product. This avoids both the surjectivity in Theorem~\ref{thm:extend} and the comparison by translations~\eqref{eq:comparison}.

\begin{proof}[Second proof of Theorem~\ref{thm:main}'s coprime comparison via smooth curves]\phantomsection\label{sec:smoothproof}
The case $g=0$ was settled above. For $g\ge1$ use the geometry through Lemma~\ref{lem:integraltop}. Take $X=M_\alpha$, $Y=M_{\alpha'}$ and $G=J$.

Over $B^\sm$ the normalized terms $A_{X,i}$ and $A_{Y,i}$ are the
ordinary local systems of fiber cohomology in degree $i$.
Locally in the analytic topology the smooth family of curves has a
section $p$. On the Picard varieties tensoring by
$\mathcal O((\chi-\chi')p)$ maps the $Y$-family isomorphically to
the $X$-family. Two choices differ on each fiber by translation in
the connected complex torus $\Pic^0(C)$, which acts trivially on cohomology. Since the maps
are between local systems, this fiberwise equality makes the pullbacks
glue. They give isomorphisms
\[
       f_i^\sm\colon A_{X,i}|_{B^\sm}\xrightarrow{\ \sim\ }
                       A_{Y,i}|_{B^\sm}
\]
preserving fiber cup products. Each local tensor operation commutes
with $J$, so the maps intertwine the period actions.

By \eqref{eq:codim} every stratum of $B\setminus B^\sm$ with
$c=\delta$ consists of integral curves. Lemma~\ref{lem:integraltop}
gives top cohomology of rank one there and on the smooth locus for
both families. Lemma~\ref{prop:full} now identifies $A_{X,i}[b]$
and $A_{Y,i}[b]$ with intermediate extensions from $B^\sm$.
Taking intermediate extensions of $f_i^\sm[b]$ and its inverse and
shifting back gives unique isomorphisms
$f_i\colon A_{X,i}\to A_{Y,i}$. Indeed the image construction of
intermediate extension is functorial, and a difference vanishing on
the open has image supported on the boundary, hence zero.
Lemma~\ref{lem:module} with $F=E$ gives an $E$-linear isomorphism
$f=\bigoplus_i f_i$, applying it also to the inverse.

In total degree $m$ take
\[
 f^{(2)}_m=\bigoplus_{i+j=m} f_i\boxtimes f_j
     \colon A_{X\times X,m}\longrightarrow A_{Y\times Y,m}.
\]
By Lemma~\ref{lem:external} both terms shifted by $[2b]$ are
intermediate extensions from $(B^\sm)^2$.
Over $(B^\sm)^2$ the comparison comes locally from the product of
two tensor operations, equivariant for $J\times J$.
Lemma~\ref{lem:module} on $B^2$ gives $E^{(2)}$-linearity of
$f^{(2)}$. Diagonal pullback and restriction of scalars give an
$E$-linear map $f_D\colon D_X\to D_Y$ with components
$\bigoplus_{i+j=m} f_i\otimes f_j$.

Consider the difference
\[
       f\overline\mu_X-\overline\mu_Y f_D
               \ \in\ \Hom_{\Dmod}(D_X,A_Y).
\]
Over $B^\sm$ all terms, including those of $D_X$, are local systems
in ordinary degree zero. By Proposition~\ref{prop:lift} the two
underlying maps agree there because $f_i^\sm$ preserve fiber cup
products. Lemma~\ref{lem:module} gives equality as module maps on
$B^\sm$. The \hyperref[prop:weak]{injectivity proved in Section~\ref*{sec:action}} with source $X$ then forces the
global difference to vanish. This last step uses only injectivity
for two inputs.

After undoing $\mathsf S$, the map
$\Psi_{\alpha,\alpha'}=\bigoplus_i f_i[-i]$ thus intertwines
$\mu_{i,j}^X$ and $\mu_{i,j}^Y$ in \eqref{eq:alg}. It is an
isomorphism, so it also preserves the unit. By
Proposition~\ref{prop:algebra} it induces $\Phi_{\alpha,\alpha'}$
in bidegree $(m,i)$ by $\HH^{m-i}(B,f_i)$ under \eqref{eq:graded}.
The identity and composition laws hold on $B^\sm$ by tensor product
of line bundles. Uniqueness of intermediate extension gives them
globally.
\end{proof}

All constructions give the same $\Psi_{\alpha,\alpha'}$, since
the translation pullbacks on smooth curves determine every $f_i$.
The integral-locus proof uses the top cohomology calculation to
characterize this comparison over $B^\sm$. The independent proof
above also uses it to exclude a nonzero product difference on the
boundary.

\begin{example}[Changing the polarization]\label{ex:polarization}
On $S=\mathbb P^1\times\mathbb P^1$ use bidegrees and take
$\beta=(3,2)$, $H=(1,1)$ and $H'=(1,2)$. The intersection pairing
$(a,b)\cdot(c,d)=ad+bc$ gives $H\cdot\beta=5$ and $H'\cdot\beta=8$.
Take $\chi=2$ and $\chi'=5$. Both pairs are admissible, although
$\gcd(5,5)=5$ and $\gcd(8,2)=2$ for the crossed pairs. On a smooth
curve of genus two the comparison is induced by tensoring from
$\Pic^6$ to $\Pic^3$ by $\mathcal O(-3p)$.
\end{example}

\begin{example}\label{ex:five}
Take $S=\mathbb P^2$, $H=H'$ the line class, $\beta=5H$ and
$(\chi,\chi')=(1,2)$. Both integers are prime to $5$, and
$(b,g)=(20,6)$. For a smooth quintic $C$ and $p\in C$, pullback along $\Pic^7(C)\to\Pic^6(C)$, $L\mapsto L(-p)$, gives the map from $H^*(\Pic^6(C))$ to $H^*(\Pic^7(C))$. Since
$1\not\equiv\pm2\pmod 5$, the ordinary cohomology rings are not
isomorphic even as graded complex algebras \cite[Theorem~1.2]{LMP}.
Theorem~\ref{thm:main} identifies the associated graded rings, in
agreement with the quintic case reported in \cite[\S0.6.2(iii)]{BMSY}.

Here are the bounds for three locally closed families, with $\epsilon_\Sigma$
as in \eqref{eq:slack}. In the last two rows the distinct reduced components
are smooth and meet transversely.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\hline
Divisor & Dimension & $c$ & $a$ & $2\epsilon$\\
\hline
Integral quintic with one ordinary node and no other singularity
 & $19$ & $1$ & $5$ & $0$\\
Quartic and a line & $16$ & $4$ & $3$ & $2$\\
Cubic and a doubled line & $11$ & $9$ & $1$ & $8$\\
\hline
\end{tabular}
\end{center}
A node at a fixed point imposes three independent linear conditions,
and the point moves in two dimensions. The one-node locus is nonempty,
as seen from $xyz^3+x^5+y^5=0$ in homogeneous coordinates $[x:y:z]$.
Its derivatives have just the common projective zero $[0:0:1]$, where
the quadratic term is $xy$. Reducibility would force more intersection
multiplicity than this single transverse intersection by B\'ezout's theorem.
In the other rows the dimensions are $14+2$ and $9+2$ by unique
factorization. For example the doubled line contributes no abelian
dimension, so $2\epsilon=2(9-6+1)=8$ in the last row. Refinement to
smaller strata can only improve these bounds. The first row lies inside $B^{\rm int}$, while the other two
meet the strict boundary condition.
\end{example}

\paragraph{Normalized Chern classes.}\label{sec:chern}

We turn to the symbols in Theorem~\ref{thm:main}\textup{(ii)},
using $M=M_\alpha$ and $M'=M_{\alpha'}$ for admissible pairs.
Assume first $g\ge1$ and $r=-K_S\cdot\beta>1$. Let $q:W\to B$
be the universal curve with inclusion $\iota:W\hookrightarrow S\times B$.
Use the length-one quotient space of \cite[\S2.2]{Z},
\[
 \begin{array}{ccc}
 Y=\mathbb P_{S\times M}(\cF)&\xrightarrow{\ j\ }& S\times M\\
 {\scriptstyle f}\downarrow&&\downarrow{\scriptstyle h^S=\id_S\times h}\\
 W&\xrightarrow{\ \iota\ }&S\times B .
 \end{array}
 \qquad p=p_M j,\qquad \xi=c_1(\mathcal O_Y(1))+j^*\kappa .
\]
We use $\mathbb P(\cF)=\operatorname{Proj}(\operatorname{Sym}\cF)$ with universal quotient $j^*\cF\twoheadrightarrow\mathcal O_Y(1)$. The proper map $j$ need not be an embedding. The map $f$ records the quotient point and the Fitting divisor. Put $e=\dim W=b+1$. Set $B^\circ=B^\sm$ and use $^\circ$ for base change to this open, so $W^\circ=q^{-1}(B^\circ)$. For a map $f$ we write $K_f,A_{f,i},P_i^f$ for its direct image, normalized pieces and filtration as in~\eqref{eq:Ai} and~\eqref{eq:filtration}.
For $h^S$ the base dimension is $b+2=e+1$. Its perverse pieces
are $A_{h^S,i}=\Q_S\boxtimes A_{h,i}$ by perverse exactness
of external product with $\Q_S[2]$. In particular, K\"unneth gives
\[
 P_i^{h^S} H^m(S\times M)
   =\bigoplus_a H^a(S)\otimes P_i^h H^{m-a}(M).
\]

\begin{lemma}\label{lem:family}
The comparisons for $h$ and $f$ are canonical isomorphisms of the
graded algebra objects $\bigoplus_i A_i[-i]$ on their respective bases.
All $A_i$ shifted by the base dimension are intermediate extensions
from the indicated smooth curve loci.
\end{lemma}
\begin{proof}
For $h$ use the coprime comparison and Lemma~\ref{prop:full} as above. For $f$, the base $W$ is
smooth since $|\beta|$ is base point free in this range. The smoothness
of $Y$, projectivity, pure fiber dimension $g$ and affine stabilizers
for the pulled-back multidegree-zero Picard group follow from
\cite[Lemma 2.1, Proposition 2.2, Lemma 2.3, Proposition 2.4 and the
following paragraph on p.~14]{Z}.
The inverse image of a stratum under $q$ has the same codimension
because every curve has pure dimension one. Nonintegral curves satisfy
$c>\delta$ by \cite[(2.2)]{Z}. On integral curves the locus of singular
marked points adds at least one to the codimension since each singular
set is finite. Thus at equality the curve is integral and the marked
point smooth. The rank-one torsion-free sheaf is locally free there,
so the quotient is unique. The fiber has the same top cohomology as
the compactified Jacobian, of rank one by Lemma~\ref{lem:integraltop}. This
also holds generically. Over $W^\circ$ one has
$Y^\circ=W^\circ\times_{B^\circ} M^\circ$ and the local line twists
used for $h$ induce the comparisons for $f$. Apply Lemma~\ref{prop:full} and
the comparison by translations~\eqref{eq:comparison}. These arguments work for either polarization.
\end{proof}

\begin{lemma}\label{lem:gysin}
The Gysin map $j_*\colon H^m(Y)\to H^{m+2}(S\times M)$ sends $P_i^f$ into $P_i^{h^S}$. Its graded maps commute with the comparisons
of Lemma~\ref{lem:family} and their external products with $\Q_S$.
\end{lemma}
\begin{proof}
First consider pullback on $W$, namely $q^*K_h\to K_f$.
A complex of perverse upper bound $b+i$ on $B$ pulls back to one
of upper bound $e+i$ since support dimensions increase by at most
one. Thus there is a canonical filtered map from the pulled-back
tower to the tower of $K_f$. Its graded maps after removing $[-i]$
are
\begin{equation}\label{eq:pull}
                         q^* A_{h,i}\longrightarrow A_{f,i}.
\end{equation}
After shift $[e]$ the source is perversely $\le0$ and the target is
an intermediate extension. Restriction to $W^\circ$ detects the map
by taking the image of the induced map from perverse degree zero.
By adjunction this proves the same injectivity for maps
$A_{h^S,i}\to\iota_*A_{f,i}$ on $S\times B$, since
$\iota^*A_{h^S,i}=q^*A_{h,i}$.

Verdier duality on $S\times B$ and \eqref{eq:DT} give the dual
injectivity for maps
\begin{equation}\label{eq:push}
             \iota_* A_{f,s}\longrightarrow A_{h^S,s}[2],
                       \qquad s=2g-i ,
\end{equation}
with the test open $S\times B^\circ$. We suppress Tate twists here.
The dual of pullback shifted by $[-2(e+g)]$ is precisely the proper
Gysin morphism $\iota_*K_f\to K_{h^S}[2]$. Dualizing the filtered
map reverses the two towers, replacing $i$ by $2g-i$. More explicitly,
in decomposition splittings for the two direct images the matrix
of pullback has entries only from $i$ to indices $\le i$, by its
filtered factorization. Dual splittings therefore give entries of
Gysin only from $s$ to indices $\le s$, and its diagonal entries are
the duals of \eqref{eq:pull} in the adjoint form. Taking hypercohomology
computes the actual graded Gysin maps, by degeneration.

Over $S\times B^\circ$ the square is Cartesian and the families of
Picard varieties are smooth. The graded map is the oriented divisor
Gysin map of $\iota$ with coefficients pulled back from $R^s h^\circ_*\Q$,
by smooth base change for the orientation class. It commutes with the
local translations. Equivalently the two maps of type \eqref{eq:push}
over this open correspond by purity to the same identity on the
identified local systems over $W^\circ$. The restriction injectivity
just proved applies to the two composites, also with different source
and target pairs. This proves the assertion globally.
\end{proof}

\begin{lemma}\label{lem:xi}
Under the comparison for $f$ one has $[\xi]_1=[\xi']_1$.
\end{lemma}
\begin{proof}
By \cite[Lemma 2.5]{Z}, $\xi\in P_1^f$. Its symbol lies in
$\HH^1(W,A_{f,1})$. Restriction to $W^\circ$ is injective on this
group. Indeed on every boundary stratum of codimension $c$ the
ordinary costalk of $A_{f,1}$ vanishes in degrees $<c+1$ by intermediate
extension. Removing strata successively proves the assertion since
$c\ge1$.

On $W^\circ$ the coefficient system is $(q^\circ)^*\cL$, where
$\cL=R^1h^\circ_*\Q$ is identified with its primed counterpart.
On a fixed smooth curve $C$, restrict to $C\times\Pic^{\chi+g-1}(C)$.
The quotient line is the universal line there. Its mixed component
in $H^1(C)\otimes H^1(\Pic^{\chi+g-1}(C))$ is preserved by a degree
translation. Indeed the changes of universal line are twists from
the two factors, and the two normalization summands also come from
the factors. This mixed component is exactly the restriction of the
symbol, by K\"unneth for the projection to $C$. The Leray edge
sequence for $q^\circ$ with coefficients $(q^\circ)^*\cL$, using
the connectedness of its fibers, gives
\[
 [\xi]_1|_{W^\circ}-[\xi']_1|_{W^\circ}
     =(q^\circ)^*\lambda
     \quad\text{in }H^1(W^\circ,(q^\circ)^*\cL),
 \qquad\lambda\in H^1(B^\circ,\cL).
\]
Here we identify the primed coefficient system with the first.
In the remaining calculations over $B^\circ$ we omit the superscript
$\circ$ on maps. Fiberwise agreement alone leaves the term $q^*\lambda$.

Let $\pr_S:S\times B\to S$ be the projection and $x=\iota^*\pr_S^*\beta$.
The first two coefficients of
\cite[(2.7)]{Z} yield
$j_*1=\beta+h^*\eta$ and
$j_*\xi=\ch^\kappa_2+\frac12(\beta+h^*\eta)^2$. Consequently
\begin{equation}\label{eq:kill}
 p_*(f^*x\,\xi)=p_{M*}(\beta\, j_*\xi)
              =\beta^2 h^*\eta\in P_0^h
\end{equation}
by the normalization $c_1(\beta)=0$. Here $\beta^2$ on the right
is the intersection number. On the smooth open the operation
$p_*(f^*x\,{-})$ on graded degree one is $q_*(x\,{-})$ with
coefficients in $\cL$. To see this, the tower there is ordinary
truncation in fiber degree, and $K_f=q^*K_h$ there. Apply the
projection formula to each pulled-back truncation. The operation
on the factor $Rq_*\Q$ is multiplication by $x$ followed by trace,
leaving the truncated $K_h$ factor unchanged. This proves the stated
formula on the graded piece. Thus \eqref{eq:kill} kills each symbol
under this operation, whereas $q_*(x\,q^*\lambda)=\beta^2\lambda$.
It follows that $\lambda=0$.
\end{proof}

\begin{proof}[Proof of the symbol and intersection formulas in Theorem~\ref{thm:main}\textup{(ii)}]
Take logarithms in \cite[(2.7)]{Z} to get
\[
 \log\left(1+\sum_{l\ge0}j_*(\xi^l)t^{l+1}\right)
       =\sum_{s\ge0}s!\,\ch^\kappa_{s+1}t^{s+1}.
\]
A term with $a$ factors at $t^{s+1}$ has perverse index at most
$s+1-a$ by multiplicativity and Lemma~\ref{lem:gysin}. Hence
\[
 s![\ch^\kappa_{s+1}]_s
    =\Gr_s^P(j_*)\big([\xi]_1^s\big).
\]
Lemmas~\ref{lem:family}--\ref{lem:xi} identify the right hand sides.
Taking K\"unneth components gives \eqref{eq:symbol} since the comparison
for $h^S$ is external product with the identity on $S$.

If $g=0$, $M\simeq B$ by \cite[proof of Proposition 2.6]{Z} and the
only nonzero graded index is zero. The classes $c_0$ are determined
by $\beta+h^*\eta$. If $r=1$, the Hodge index theorem and ampleness
give $\beta^2=K_S^2=1$ and $\beta=-K_S$ numerically. Every curve is
integral by its anticanonical degree. Since $\beta^2=1$ and stability on integral curves is independent of polarization, tensoring by $\mathcal O_S((\chi-\chi')\beta)$ defines an isomorphism $M'\to M$. Its pullback gives the canonical comparison by restriction to smooth curves. Uniqueness of normalization cancels this twist and any universal twist from the moduli space.

For a different common $D_0$ write the change of twisting class as
$u_S+u_M$. The new $c_1(D_0)=0$ gives
\[
 (D_0\cdot\beta)u_M=-c_1(D_0)-(D_0\cdot u_S)h^*\eta
\]
where the right side uses the original normalization and $h^*\eta=c_0([\mathrm{pt}])$ has weight zero for the point class $[\mathrm{pt}]\in H^4(S)$. In particular
$u_M\in P_1$ and its symbol is preserved. Expansion of the exponential
gives the new symbol as
$\sum_{l=0}^s [u_M]_1^l[c_{s-l}(\gamma)]_{s-l}/l!$,
since every factor from $u_S$ lowers the possible index. This
proves the assertion for the changed normalization.

Filter $\mathcal T$ by weight at most $i$. By $P=C$~\cite[Theorem 1.2]{Z}, evaluation
is a strict filtered surjection. Equivalently, each $P_i$ is spanned
by images of monomials of weight at most $i$. The triangular change
above and its inverse preserve this fact. The kernel of graded
evaluation is generated by the maximal-weight parts of relations.
Indeed a homogeneous polynomial mapping to lower filtration can be
corrected by a lower-weight polynomial by strictness. Equation
\eqref{eq:symbol} therefore identifies the initial ideals.

In degree $2(b+g)$ only index $2g$ contributes, by the perverse
cohomology bound on a $b$-dimensional base. The top coefficient
$A_{h,2g}$ is constant by intermediate extension and fiber integration.
The corresponding trace on $H^{2b}(B,A_{h,2g})$ is integration on $B$,
by composition of proper traces (or by testing a point in $B^\circ$).
Translations preserve this normalization. Thus the comparisons preserve
the top trace, proving the intersection formula. At the same total
cohomological degree a product of weight less than $2g$ integrates
to zero.
\end{proof}

\paragraph{Semistable sheaves and the intersection pairing.}\label{sec:semi}

Return to the del Pezzo surface and to the notation of
Theorem~\ref{thm:main}\textup{(i)}. Write $B^\sm$ for the smooth curve locus
and $\pi^\sm:\mathcal C^\sm\to B^\sm$ for its universal curve.
We first specify the support input, since an isomorphism of filtered
vector spaces alone would not give a canonical product.

\begin{lemma}[Full support for the semistable spaces]\label{lem:semisupport}
For every $H,\chi$ of Theorem~\ref{thm:main}\textup{(i)} the space $M$ is
irreducible of dimension $N$. There are canonical identifications
\begin{equation}\label{eq:semisupport}
 A_{M,i}[b]\simeq
 \IC_B\!\left(\textstyle\bigwedge^i R^1\pi^\sm_*\Q\right)
 \quad(0\le i\le2g)
\end{equation}
and all other pieces vanish. The normalization over $B^\sm$ is the
Jacobian identification by translations and Abel pullback. On
$C=C_y$ this uses the map
\[
 C\longrightarrow\Pic^{\chi+g-1}(C),\qquad
 z\longmapsto\mathcal O_C\big(z+(\chi+g-2)p\big),\qquad p\in C .
\]
Changing $p$ is a translation on the target.
\end{lemma}
\begin{proof}
The support theorem used here is \cite[Remark 0.2 and Theorem 0.4]{MS}
with \cite[Corollary 1.3]{Y}. We detail the extension to arbitrary
del Pezzo surfaces. It is the stack estimate in the latter reference
that supplies \cite[Proposition 2.6, (40)]{MS}. The filtered vector
space result \cite[Theorem 1.4]{Y} is a consequence of the same input.

Let $q\colon\mathfrak M\to M$ be the good moduli morphism from the unrigidified semistable stack. This stack is smooth of dimension $\beta^2=N-1$.
Indeed a nonzero image $I$ of $F\to F(K_S)$ would have reduced
slope at least that of $F$ as a pure quotient. The subsheaf
$I(-K_S)\subseteq F$ would have strictly larger slope since $-K_S$
is ample. Serre duality therefore kills $\Ext^2(F,F)$, and
Riemann--Roch gives the asserted stack dimension. Yuan's bound on the
fibers of $hq$ is $g-1$. Thus every component dominates $B$. The
Picard stack over $B^\sm$ is irreducible, so $\mathfrak M$ and its
good moduli space $M$ are irreducible. The generic fiber of $h$ gives
$\dim M=b+g$. This reasoning uses no constant-stabilizer assumption
on strictly semistable fibers.

For clarity, the support inequality in \cite[Theorem 1.8 and
\S\S2.3, 3]{MS} uses the bound $\tau_{>2g}K_M=0$ on the complex.
For the stack calculation in \cite[\S3.1]{MS} fix an auxiliary
prime $\ell$ and use $\Q_\ell$ and the
one-sided bounded categories $D^+$ for $Rq_*$ and $D^-$ for $Rq_!$.
The stack estimate gives $\tau_{>2g-2}R(hq)_!\Q_\ell=0$.
The splitting in \cite[Propositions 3.2--3.4]{MS} places
$\IC_M(\Q_\ell)[-N]$ in $Rq_*\Q_\ell$ as a summand. Duality on the
smooth stack of dimension $N-1$ therefore places
$\IC_M(\Q_\ell)[-N+2]$ in $Rq_!\Q_\ell$, ignoring Tate twists.
Properness of $h$ gives the required bound with $\ell$-adic coefficients.
For the resulting bounded complex on $B$ the same vanishing holds over
$\Q$ by comparison and faithful scalar extension. This is where the fiber
estimate replaces the toric hypothesis, as explained in
\cite[Remark 0.2]{MS}.

If $g=0$, then $N=b$ and $\tau_{>0}K_M=0$. Thus $K_M[b]$
lies in perverse degrees $\le0$, and self-duality makes it perverse.
A simple summand supported in codimension $c>0$ would contribute
ordinary degree $c$ to $K_M$ on a dense stratum of its support,
contrary to the same vanishing.

Now suppose $g\ge1$. The support inequality bounds the codimension
of any support by its generic affine rank, so \eqref{eq:codim}
forces the generic curve of the support to be integral. To see why no proper support remains even among singular
integral curves, restrict to $B^{\rm int}$. There all sheaves are
stable for every $H$. This open family is smooth in total, has pure
$g$-dimensional fibers and the Picard action of
the proof of Theorem~\ref{thm:main}. Indeed the smoothness follows from the
same obstruction vanishing on the stable locus, and the fiber is the
compactified Jacobian of the integral locally planar curve.
The rank argument in Lemma~\ref{lem:integraltop} applies without coprimality
on this open. Lemma~\ref{prop:full} there gives intermediate extension
from $B^\sm$. This excludes every proper support meeting $B^{\rm int}$.
Thus in both cases all supports are full.
On $B^\sm$ the graded terms are the
cohomology systems of the Picard torsor. Their Abel identifications
are independent of translations, and intermediate extension proves
\eqref{eq:semisupport} with the indicated normalization.
\end{proof}

\begin{lemma}[Dual filtrations]\label{lem:dualfiltration}
For the intersection pairing of $M$ one has
\begin{equation}\label{eq:orth}
 \big(P_i\IH^k(M)\big)^\perp
     = P_{2g-i-1}\IH^{2N-k}(M).
\end{equation}
The comparisons defined by \eqref{eq:semisupport} preserve the induced
perfect pairings on complementary graded pieces.
\end{lemma}
\begin{proof}
We use the self-duality of the intersection complex normalized by the
complex orientation on the regular locus. Over the proper base $B$,
Verdier duality gives, in Betti notation,
\[
 \mathbb D_B K_M\simeq K_M[2N],\qquad
 \mathbb D_B A_{M,i}\simeq A_{M,2g-i}[2b].
\]
The dual of the inclusion $\ptau_{\le b+i}K_M\to K_M$, after shifting
by $[-2N]$, is the quotient $K_M\to\ptau_{\ge b+2g-i}K_M$.
The kernel on complementary hypercohomology is therefore exactly
the right side of \eqref{eq:orth}. This proves the formula and
perfectness on the quotients. By functoriality of the dual truncation
triangles the induced pairings are those from the duality of the
successive quotients $A_{M,i}[-i]$ and $A_{M,2g-i}[-(2g-i)]$,
with the inherited shift signs.

On $B^\sm$ these dualities are the fiber Poincar\'e dualities with
the common orientation of the base. Every translation is an
orientation-preserving isomorphism of the Picard fibers. Consequently
the two composites expressing compatibility with duality agree there.
After the displayed shifts these are maps between perverse intermediate
extensions, so they agree on $B$. Taking hypercohomology proves the
assertion without choosing self-dual decomposition splittings.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(i)}]
Fix an ample integral $H_0$ and use the smooth reference
$M_0=M_{\beta,1}^{H_0}$. Shift the identifications of
Lemma~\ref{lem:semisupport} back by $[-b-i]$. Their direct sum gives a comparison $\theta_M\colon\cR_M\xrightarrow{\sim}\cR_{M_0}$ through the common intermediate extensions. If $\mu_0$ and $\eta_0$ denote the product and unit of the reference algebra, define
\begin{equation*}
 \mu_M=\theta_M^{-1}\circ\mu_0\circ(\theta_M\otimes\theta_M),\qquad
 \eta_M=\theta_M^{-1}\circ\eta_0\,.
\end{equation*}
On any two admissible references these same identifications give
the comparison just proved for stable sheaves, since the translation maps
on $B^\sm$ determine their extensions. Thus the product is independent
of reference and the comparisons compose. Degeneration of the perverse
tower by the decomposition theorem identifies its hypercohomology
with the stated associated graded. In particular, conjugating by
the maps $\theta_M$ reduces the degree-one classification for these
algebras to \eqref{eq:faithful} for $M_0$ over $B^\sm$.
For $g\ge1$, condition \eqref{eq:rank} follows from
\eqref{eq:codim} and Lemma~\ref{lem:integraltop}. For $g=0$,
$M_0\simeq B$ with the trivial group action suffices.

The top group is entirely in index $2g$ and the unit in index zero,
as follows by comparison with $M_0$. The unit corresponds to the
constant section on the dense smooth locus. It is therefore the
canonical generator of $\IH^0(M)$, and pairing against it is the
normalized top trace. By Lemma~\ref{lem:dualfiltration} this trace
is preserved. On the smooth reference the graded trace of a product
of complementary classes is the ordinary integral of the product of
their lifts. This equals their Poincar\'e pairing. Transporting this
identity and using the same lemma gives \eqref{eq:traceIH}.
\end{proof}

\begin{example}[Strict semistability in degree four]\label{ex:four}
For $S=\mathbb P^2$, $H$ the line class and $\beta=4H$, take $\chi=0$.
For four lines $\ell_j$ in the plane, each $\mathcal O_{\ell_j}(-1)$ is stable with Hilbert polynomial $m$. Thus $\bigoplus_{j=1}^4\mathcal O_{\ell_j}(-1)$ is strictly semistable. Here $g=3$
and $N=17$. Theorem~\ref{thm:main}\textup{(i)} identifies the graded intersection
algebra with the associated graded cohomology algebra for $\chi=1$, with perfect
pairings between bidegrees $(k,i)$ and $(34-k,6-i)$.
\end{example}

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(iii)}]\phantomsection\label{proof:chow}
Write $M_1,M_2,M_3$ for the three smooth spaces of admissible data.
For $g=0$ all three are $B$ and the assertion is immediate.
Otherwise write $G_L\subset M_1\times_B M_2$ for the graph closure
representing $\Gamma_L$ and similarly for $G_K$. Over $B^{\rm int}$
the tensor operation gives an isomorphism by the rank-one description
used in the first proof. We use the convention of
\cite[\S2.2, (14)--(17)]{MSY} for relative correspondences. In
particular, refined pullback along the diagonal of the smooth $M_2$
of codimension $N$ gives a class on $G_L\times_{M_2}G_K$ of dimension
$2N-N=N$. With $p_{13}$ the projection to the first and last
factors, our convention is
\[
 \Gamma_K\circ\Gamma_L
    =(p_{13})_*\Delta_{M_2}^{!}\big([G_L]\times[G_K]\big).
\]
This class is supported on the closed image
\[
 Z_{13}=\operatorname{im}\big(G_L\times_{M_2}G_K\to M_1\times_B M_3\big)
\]
in the sense that it comes from $\mathrm{CH}_N(Z_{13})$
\cite[Tags 0FBI, 0FBM and 02RX]{Stacks}.
We bound this image even over nonreduced curves.

Fix $C=C_y=\sum m_\nu C_\nu$. Remove from the normalization of $C_\nu$
the preimages of all singular points of $C_{\rm red}$ and call the
remaining smooth open $U_\nu$. Its thickening in $C$ has nilradical
$I$. For a coherent sheaf $F$ on $C$, put
\[
 d_\nu(F)=\bigotimes_{j\ge0}
      \det_{U_\nu}(I^j F/I^{j+1}F)\ \in\Pic(U_\nu),
\]
using restriction to the thickening. Determinants here include the
effective divisor of the torsion part with its lengths. This is a
homomorphism from the Grothendieck group $G_0(C)$ of coherent sheaves.
Indeed the product is unchanged using any finite filtration with
factors killed by $I$, by common refinement and multiplicativity
of determinant on a smooth curve. The induced filtrations on a
subsheaf and quotient give additivity. For a sheaf with Fitting
divisor $C$ the sum of the ranks of the layers is $m_\nu$, hence
\[
 d_\nu(F\otimes L)=d_\nu(F)\otimes (L|_{U_\nu})^{\otimes m_\nu}.
\]

For a closed pair $(F,F')\in G_L$ we have
$[F']=[F\otimes L]$ in $G_0(C)$. To prove this, specialize a point
of the open graph over a discrete valuation ring with uniformizer
$t$ to the given pair, using a curve through it meeting the open
graph and normalizing. Pull back the two universal sheaves and the
universal divisor to this trait. The ideal of the divisor annihilates
both generic fibers by the Fitting property, hence both families
by flatness over the trait. After twisting the first family the
generic fibers are isomorphic, allowing a finite base extension.
After such an extension we use $t$ for a uniformizer of the new
discrete valuation ring. Clearing denominators extends this isomorphism to a map of the
families, injective by flatness, with cokernel $Q$ killed by a
power of $t$. Restriction to the special fiber gives the difference
$[Q/tQ]-[Q[t]]$, where $Q[t]=\ker(t:Q\to Q)$. This difference is
additive by the kernel-cokernel sequence and zero for sheaves
annihilated by $t$. Filtering $Q$ by powers of $t$ proves the claim.
Applying this twice, each pair $(F_1,F_3)$ in the fiber $Z_{13,y}$
satisfies
\begin{equation}\label{eq:detmatch}
 d_\nu(F_3)=d_\nu(F_1)\otimes
                 ((L\otimes K)|_{U_\nu})^{\otimes m_\nu}
 \quad\text{for every }\nu .
\end{equation}

Consider the map
\[
 J_y\times Z_{13,y}\longrightarrow X_{\alpha,y}\times X_{\alpha'',y},
 \qquad(P,F_1,F_3)\longmapsto(F_1\otimes P,F_3).
\]
In a fiber the pair is determined by $P$. By \eqref{eq:detmatch}
the ratio $R$ of any two such line bundles satisfies
$(R|_{U_\nu})^{\otimes m_\nu}\simeq\mathcal O_{U_\nu}$.
On the complete normalizations, the possible classes of $R$ thus
form a countable set. Indeed the kernels of restriction are generated
by divisors on finitely many omitted points, and multiplication by
$m_\nu$ on each Jacobian is finite. A constructible subset of a
complex variety contained in a countable set is finite. The image
of a fiber in the product of the Jacobians is consequently finite.
The map from $J_y$ to that product has kernel of dimension $\delta$,
so all fibers of the displayed map have dimension at most $\delta$.
It follows that
\[
 g+\dim Z_{13,y}\le 2g+\delta,\qquad
 \dim Z_{13}|_\Sigma\le b-c+g+\delta<N
                  \quad(\Sigma\cap B^{\rm int}=\varnothing),
\]
using \eqref{eq:codim}. There are no dimension-$N$ cycles on this
boundary of $Z_{13}$. Over integral curves the two graphs compose
transversely with multiplicity one. The closure of that graph belongs
to $Z_{13}$, so Chow localization proves \eqref{eq:graph}.

The trivial twist from a space to itself gives its diagonal, since
the open locus is dense by the dimension formula. Taking $K=L^{-1}$
therefore gives the inverse in both orders. On smooth curves the
cohomological correspondence acts by pushforward of an isomorphism,
the pullback of the inverse twist. It agrees with $u_{N_C}^*$ of
Section~\ref{sec:main} for $N_C=L^{-1}|_C$.
By full support the induced maps on all perverse pieces agree with
$\Psi_{\alpha,\alpha'}$. This proves the claimed realization.
\end{proof}

\section{Universal compactified Jacobians}\label{sec:small}

In this section we use the notation of Theorem~\ref{thm:jac}, with $b=3g-3+n$ and $\chi=d+1-g$. We apply the smooth
total space hypotheses in \eqref{eq:hyp} to resolutions, allowing
the relative good moduli space $Z$ itself to be singular.
Work on connected \'etale scheme charts $B\to\cB$, shrinking when
needed. We keep the letter $Z$ for the relative good space on a chart.
Write $B^\circ$ for the smooth curve locus. We first record a consequence
of full support that avoids local equations for a wall contraction.

\begin{lemma}[Smallness from full support]\label{lem:small}
Let $r:V\to Z$ be projective birational, with $V$ smooth irreducible
of dimension $N$. Let $\rho:Z\to B$ be proper. Assume $r$ is an
isomorphism over the inverse image of a dense open of $B$, and every
simple perverse constituent of $R(\rho r)_*\Q_V[N]$ has support $B$.
Then $r$ is small in the sense of~\eqref{eq:small}.
\end{lemma}
\begin{proof}
Stratify $Z$ for $K=Rr_*\Q_V[N]$ with constant fiber dimension $l$
on each stratum of dimension $s$. If smallness fails, the maximum
$e$ of $2l+s-N$ over strata with $l>0$ is nonnegative. Then
$K$ is perversely $\le e$ by the support inequalities, including on
strata with $l=0$. Choose a stratum $S$ attaining $e$ with $l>0$.
Along $S$ the ordinary group $\cH^{e-s} K$ is top cohomology
$H^{2l}$ of the fibers. In a decomposition of $K$, only perverse
degree $e$ can contribute, and only supports $\overline S$ can do so
by the strict stalk bound for intermediate extension from a larger
support. Here the strata may be refined to be adapted to the simple
summands and we take a dense stratum in the maximizing locus.
The $l$th power of a relatively ample class gives a nowhere zero
constant section in this top local system. Semisimplicity on the
stratum therefore gives a summand $\IC_{\overline S}[-e]$ with
constant generic coefficients. Its pushforward by $\rho$ is nonzero
since $\IH^0(\overline S)\ne0$, and it is supported over the boundary
of $B$. This contradicts full support.
\end{proof}

\begin{lemma}[Local fine models]\label{lem:localfine}
After \'etale localization there is a projective birational morphism
$r:V\to Z$ from a smooth fine compactified Jacobian, an isomorphism
above $B^\circ$. Every such adjacent-chamber contraction is small.
\end{lemma}
\begin{proof}
We give details of the localization, in particular when $n=0$.
We use the twisted Simpson description of \cite[Corollary 4.3]{KP}.
To fix the signs, take a rational representative of $\phi$ in the
same face. This preserves the tests for stability and semistability
since the wall arrangement is locally finite and rational.
For the relative dualizing line bundle $\omega$ and markings $p_1,\ldots,p_n$, take $M=(\omega(\sum_{i=1}^n p_i))^{\otimes m}$ with $m\gg0$ so that
\[
 \psi=\phi+\operatorname{multideg} M
              -\tfrac12\operatorname{multideg}\omega
\]
is positive on every component of every stable graph. Its total is
$u=d+1-g+\deg M>0$. By the multidegree isomorphism of
\cite[Theorem 1]{KP}, after clearing denominators a positive multiple
of $\psi$ is realized by a relatively ample line bundle $A$.
Indeed the multidegree map is defined over $\Q$, and positivity
on each component gives relative ampleness. Now \cite[(18)]{KP}
recovers~\eqref{eq:phitest} by testing $F\otimes M$ with $A$, since $u\deg_D A/\deg A=\phi(D)+\deg_D M-\tfrac12\deg_D\omega$. Put $h=\deg A$. Choose one section
$\sigma$ through the smooth locus \'etale locally. For a small positive
rational $t$ use the rational polarization
\[
                        A_t=(1-t)A+t h\,\sigma
\]
in additive notation, clearing denominators. For each nonempty
proper union $D$ of components the slope test for the torsion-free
quotient of $(F\otimes M)|_D$ is a lower bound on its Euler
characteristic. Its right hand side becomes
\[
    u\,\frac{\deg_D A}{h}
      +tu\left(\mathbf 1_{\sigma\in D}-\frac{\deg_D A}{h}\right).
\]
These tests suffice because a pure quotient of a rank-one sheaf with
proper one-dimensional support is its torsion-free restriction to that
support. The parenthesis never vanishes. Only finitely many fractions
occur, so one can avoid every equality without crossing any initially
strict integer bound. The new semistable objects are stable and remain
semistable for $A$. This gives a local perturbation as in \cite[\S5]{Wu}.

The relative Simpson construction
\cite[Proposition 3.30 and Lemma 3.33]{KP17},
\cite[Corollaries 4.3--4.4]{KP}, applied on the chart, gives a
projective fine space $V$ after rigidification. A global choice of universal
sheaf is unnecessary. In the pure Simpson space the condition of rank
one on every component is open and closed. Near a given fiber take
sections through smooth points on every component where the sheaf
is locally free. These ranks are locally constant in a flat family
after shrinking. The sum of the sections stays relatively ample and
therefore still meets every component. The ranks are also unchanged by
passage to the Jordan--H\"older graded sheaf. This proves the assertion
on the parameter space and hence on its good quotient. The same
construction for the original stability gives $Z_B$ on the chart.
Here the good quotients commute with \'etale base change and are
unique by \cite[Proposition 4.7 and Theorem 6.6]{Alper}, applied to the
locally noetherian moduli stacks. Their identifications on overlaps
therefore satisfy the cocycle condition. Descent gives the proper
representable map $\rho$ over $\cB$. This argument uses only an
\'etale atlas. As above, we write $Z$ for $Z_B$ on a chart.
The stable locus for $A_t$ maps to that good quotient by forgetting
the perturbation. This gives $r$, projective by its graph and an
isomorphism over smooth curves. When the perturbation is global,
the contractions also descend by the same uniqueness.

The total stable space is smooth of dimension $b+g$. Indeed the
deformation space here is that of a nodal curve with a rank-one
torsion-free sheaf, with smooth markings and with scalar automorphisms
removed, as in \cite[Lemma 3.33]{KP17}. The chart is \'etale over the
moduli stack, and the stability test selects an open, so this local
calculation is unchanged. The full semistable stack is likewise smooth
before good quotient \cite[proof of Proposition 3.7]{Wu}. Its relative
good space is normal by \cite[Theorem 4.16(viii)]{Alper}. The fibers of
$V$ have pure dimension $g$ by \cite[Theorem A]{MRV}. Consequently
every component of $V$ dominates $B$, and the smooth generic Picard
fiber gives irreducibility. Likewise $Z$ is the closure of the generic
Picard family. In the deformation of a curve with its sheaf, a node
where the sheaf is nonfree has smoothing parameter $t_e=u_ev_e$ in
two independent parameters. At a free node the smoothing parameter
is unrestricted. The map to these local deformations is formally
smooth \cite[\S3, Definition 3.11 and Corollary 3.17]{CMKV}.
Thus the smooth-curve locus is dense in the semistable stack by
openness of semistability, and hence dense in its good quotient.
This proves that $r$ is birational and onto.

For the universal curve $\mathcal C\to B$ on the chart take
$G=\Pic^0(\mathcal C/B)$, with
$G_y=\{L\in\Pic(C_y):\deg(L|_{C_v})=0\text{ for all }v\}$.
It is smooth, separated and of finite type with connected
$g$-dimensional fibers
\cite[\S9.4]{BLR}. Tensor product acts on both spaces, since it preserves
the numerical tests and S-equivalence and descends to the good quotient
by smooth base change. A stabilizer on $Z$ preserves the polystable
representative up to isomorphism. Pullback to the normalization modulo
torsion gives a line bundle on every component. Hence the stabilizer
lies in the torus kernel of pullback to the normalization. The same
argument applies on $V$.

On the stratum with dual graph $\Gamma$ the independent node smoothing
parameters and the normalization sequence give
\[
 c=|E(\Gamma)|,\quad \delta=b_1(\Gamma),\quad
                  c-\delta=|V(\Gamma)|-1
\]
as in \cite[Proposition 4.7]{Wu}. Refinement can only increase $c$.
Thus $c=\delta$ forces the curve to be integral. Its compactified Jacobian is
irreducible by \cite[Theorem 2.3 and Remark 2.7]{MRV}. Thus the rank
condition of Lemma~\ref{prop:full} holds for the fine space relative to
$B^\circ$. Its direct image has full support. Lemma~\ref{lem:small}
proves smallness. This reasoning applies to every fine perturbation
giving a contraction as above.
\end{proof}

\begin{lemma}[Lifting translations]\label{lem:lift}
On a chart, every projective small resolution $r:V\to Z$ with smooth
source carries a unique lift of the relative $G$-action. The composite
$h=\rho r$ satisfies all hypotheses of the comparison by translations~\eqref{eq:comparison} relative
to $B^\circ$ for comparison with a fine model.
\end{lemma}
\begin{proof}
The small-map theorem \cite[Remark 4.2.4]{dCM} gives
\begin{equation}\label{eq:smallic}
 Rr_*\Q_V\simeq\IC_Z^0,\qquad Rh_*\Q_V\simeq R\rho_*\IC_Z^0 ,
\end{equation}
canonically by normalization on the isomorphism locus. The same holds
for the local model of Lemma~\ref{lem:localfine}. Proper base change
therefore gives vanishing of fiber cohomology above $2g$ and the
same top ranks for both. A nonempty proper variety has nonzero top
cohomology, so every fiber has dimension at most $g$. Each component
has dimension at least $g$ by the $b$ local parameters on $B$.
This proves the fiber condition and the rank assertion at equality.

For the lift, $r$ is an isomorphism on $Z_{\rm reg}$ and its inverse
image has complement of codimension at least two. Indeed the positive
fiber strata have inverse images of codimension at least two by
smallness. Elsewhere use normality and finite birationality. Over
the regular locus the Jacobian determinant of a birational map between
smooth varieties could vanish only along an exceptional divisor,
which is excluded. The action automorphism $(t,z)\mapsto(t,tz)$ of
$G\times_B Z$ preserves $G\times_B Z_{\rm reg}$ since the projection
to $Z$ is smooth. Compare the two projective maps from $G\times_B V$
to $G\times_B Z$, one given by base change and the other followed by
this automorphism. The two sources are smooth and identified over this
regular open, with complements of codimension at least two.

Transport a relatively ample line bundle pulled back from $V$ on one
source to the other over the common open. It extends uniquely to a
line bundle on the full source by reflexive extension and local
factoriality \cite[Tag \taglink{0EBJ}]{Stacks}. On the identity slice
it recovers the original bundle by the same codimension argument on
$V$. Hence it is relatively ample over a neighborhood of that slice
in $G\times_B Z$, by openness of fiber ampleness
\cite[Tag \taglink{0D2S}]{Stacks}. Properness of $Z/B$ allows this
neighborhood to contain $O\times_B Z$ for an open $O\subset G$
containing the identity section. Over that neighborhood all pushforwards
of nonnegative powers agree, by extension of sections across codimension
two on both sources. By relative ampleness the two maps into the
relative Proj of the common section algebra are open immersions
\cite[Tag \taglink{01VJ}, part (5)]{Stacks}. Their images are also
closed, since the sources are proper and the relative Proj is
separated over the common base. They agree on the common dense open over the regular
locus, so their images have the same closure and hence coincide.
This identifies the two models and gives the lift on $O$.

Multiplication $O\times_B O\to G$ is smooth surjective, since each
geometric fiber of $G$ is irreducible and every translate of one
nonempty open meets any other. Compose two local lifts and descend.
The two maps on the overlap agree on the dense open over $Z_{\rm reg}$,
hence everywhere by separatedness, since the overlap after product
with $V$ is smooth over $V$. The same argument gives the action laws
and uniqueness. Stabilizers are closed subgroups of the affine
stabilizers on $Z$. Over $B^\circ$ the resolution is the usual Picard
torsor, and any two degrees are related locally by line twists. This
completes the verification.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:jac}\textup{(i)}]\phantomsection\label{sec:jac}
Choose a global reference fine family $V_0$ of degree $g$. For
example, take Simpson stability with the log canonical polarization
$\omega(\sum p_i)$ and no twist. The sheaves in this family have
Euler characteristic $g+1-g=1$.
The slope threshold for every proper nonempty subcurve is strictly
between zero and one, so the stability condition from
\cite[(18)]{KP} is nondegenerate. This works also for $n=0$ in the
stable range.

On each chart $B$, Lemma~\ref{lem:localfine} and \eqref{eq:smallic}
identify the perverse pieces of $K_Z=R\rho_*\IC_Z^0$ as intermediate
extensions from $B^\circ$, in agreement with \cite[Theorem 1.1]{Wu}.
Consequently on the stack, writing $\gamma$ for the universal smooth
curve over $\cM_{g,n}$, we have canonical identifications
\begin{equation}\label{eq:jac}
 (\pH^{b+i}K_Z)[-b]
   \simeq\IC_{\cB}\big(\textstyle\bigwedge^i R^1\gamma_*\Q\big)[-b]
   \simeq A_{V_0,i}\qquad(0\le i\le 2g).
\end{equation}
Here the smooth-curve identification is the usual one for Jacobians
by pullback along $C\to\Pic^d(C)$, $x\mapsto \mathcal O_C(x+(d-1)p)$ for $p\in C$, in degree one and by exterior powers in higher degrees. Changing $p$ translates the map and leaves the pullback unchanged. Intermediate
extension is compatible with \'etale restriction, and the identifications
are unique since intermediate extension has no boundary subobjects
or quotients. This gives descent in the perverse heart.

We explain why the graded cup product on a global smooth model is
available on the stack. Work with the analytic sheaf categories
on an \'etale atlas and its \v{C}ech nerve. The period chains, direct
images, diagonal cup map and normalized towers of Sections~\ref{sec:action} and~\ref{sec:cup}
pull back compatibly because the charts are locally analytic
isomorphisms and the direct images are proper. In particular the
restriction of the diagonal source to a chart is the small diagonal
pullback formed there, using the external family on the product of
two charts. The equivariant lift of the fixed cup map in
Proposition~\ref{prop:lift} has contractible space of choices on every
chart and every overlap. It therefore descends. More explicitly,
sheaves satisfy descent, as do diagrams and their module structures
by taking the operation maps and their coherences in the limit.
The fiber over the prescribed cup map is the limit of the local
contractible fibers. This uses no closed-embedding assertion for
the diagonal of the stack.

The stacks in this proper pushforward have finite stabilizers.
For a proper representable morphism the direct images with and
without proper supports agree. The two weight bounds therefore give
purity, and the pure direct image splits
\cite[Proposition 3.22 and Corollaries 3.23--3.24]{T2}.
For the smooth model take a splitting inducing the identity on
graded pieces. The filtered lift shows that product from indices
$i,j$ has no component above $i+j$. Projecting associativity to
$i+j+k$ on three inputs therefore proves associativity on the
leading pieces. The unit and symmetry follow in the same way,
with the ordinary derived signs, as in Proposition~\ref{prop:algebra}.
This gives a graded algebra object on $\bigoplus_i A_{V_0,i}[-i]$
whose hypercohomology product is the perverse graded cup product.

Transport this algebra through \eqref{eq:jac}. In particular for a
singular $Z$ we never need a cup map on $\IC_Z^0$ itself. To verify
independence and compatibility, compare the reference and any smooth
model of Lemma~\ref{lem:lift} on a chart. The comparison~\eqref{eq:comparison}
identifies their products by exactly the translation comparison
in~\eqref{eq:jac}. For global models the action lifts of Lemma~\ref{lem:lift} agree on overlaps by uniqueness and therefore descend. To compare the transported products on the stack, retain the equivariant structures. On each chart the graded comparison and its total external square lift to module maps by
Lemmas~\ref{lem:module}--\ref{lem:external}. Their lifts are unique with discrete
mapping spaces by the perverse bounds there, so agree coherently
on overlaps. After diagonal pullback, the negative degree equivariant
Ext groups vanish on each chart and overlap by
Proposition~\ref{prop:strict}. Thus the mapping spaces for the graded
product are discrete as well. Descent of the local equality in these
spaces proves global equality. This is the step that permits us to
pass from the comparison on charts to equality of products in the
derived category.

Finally, degeneration for $K_Z$ gives
$\Gr_i^P\IH^k(Z)=\HH^{k-i}(\cB,(\pH^{b+i}K_Z)[-b])$.
After shift by $[N]$ the small-map identifications in
\eqref{eq:smallic} on $Z$ are maps between perverse intermediate
extensions normalized on the regular locus, so they glue on overlaps.
Applying $R\rho_*$ and perverse truncation gives an isomorphism of
the entire towers. The transported product
therefore has the asserted compatibility with every stated small
resolution. The comparisons compose because their restrictions to
smooth curves do and the linear maps in \eqref{eq:jac} are unique.
\end{proof}

\paragraph{The obstruction to proper small resolutions.}\label{sec:global}
\begin{proof}[Proof of Theorem~\ref{thm:jac}\textup{(ii)}]
We first give a local obstruction. Let a cyclic group $H$ of prime
order $p$ act on a normal variety $W$. Suppose there is an $H$-fixed
arc $\gamma\colon\operatorname{Spec}\mathbb C[[s]]\to W$ with
generic point in $W_{\rm reg}$, and a regular function $z$ with
\begin{equation}\label{eq:arc}
 \operatorname{div}(z)=\sum_{i\in\mathbb Z/p\mathbb Z}D_i,\qquad
 \sigma D_i=D_{i+1},\qquad \operatorname{ord}_s\gamma^*z=1,
\end{equation}
where $\sigma$ generates $H$ and the $D_i$ are effective Weil
divisors. There is no $H$-equivariant proper small resolution.
Indeed the regular-locus argument of Lemma~\ref{lem:lift} uses
only properness, normality and the absence of exceptional divisors.
It applies also to algebraic spaces by \'etale localization. Thus
$\gamma$ lifts uniquely over the same valuation ring by
\cite[Tag 0A40]{Stacks} and the lifted arc is fixed. On the smooth source the strict transforms of the
$D_i$ are Cartier and sum to the divisor of the pulled-back function,
since there are no exceptional divisors. Their orders along the lift
are equal nonnegative integers whose sum is one. This is impossible.
The obstruction persists on an equivariant \'etale neighborhood
with a fixed lift of the closed point. The arc lifts uniquely with
that center by Hensel's lemma, and the pulled-back divisors still
satisfy \eqref{eq:arc}, even if their components split.

Suppose \eqref{eq:global} fails. Thus $n=0$, $g\ge2$ and a prime $p$
divides both $\chi=d+1-g$ and $2g-2$.
Construct a stable curve $C$ with $p$ smooth components $C_v$ indexed by $v\in\mathbb Z/p\mathbb Z$,
cyclically permuted by an actual automorphism. For $p=2$ take two
copies of $\mathbb P^1$ and identify the corresponding points in
identical lists of $g+1$ distinct points. The exchange of the copies
preserves the gluing. Each component has at least three branches and
the graph has first Betti number $g$. For odd $p$ one has $p\mid g-1$.
Take $p$ copies of a smooth curve of genus $(g-1)/p\ge1$ with two
distinct marked branches, gluing the second on each copy to the first
on the next cyclically. Rotation acts on this curve, and the graph has
first Betti number one. In either case the arithmetic genus is $g$.
Write $\Gamma$ for the dual graph.

Choose identical line bundles $F_v$ of Euler characteristic $\chi/p$
on the copies, and put $F=\bigoplus_v (i_v)_* F_v$ for the component
inclusions $i_v:C_v\to C$. Thus $\chi(F)=\chi$ and $\deg F=d$.
Use the universal line bundles $A,M$ of Lemma~\ref{lem:localfine} for
$\phi$, with $h=\deg A$ and $u=\chi+\deg M>0$. Symmetry forces
$\deg_{C_v}A=h/p$ and $\deg_{C_v}M=\deg M/p$. Thus
$F_v\otimes M|_{C_v}$ has Euler characteristic $u/p$ and each
pushforward is stable of the same reduced slope. In particular $F$
is polystable. The summands have disjoint generic supports and are
simple, with no morphisms between different summands by purity.
Write $\sigma$ for the automorphism permuting the copies and
$H=\langle\sigma\rangle$. The chosen identifications give a genuine
$H$-linearization of $F$, which is nonfree at all nodes.
Since $\deg_{C_v}\omega_C=(2g-2)/p$, the same equal-slope argument
also makes $F$ polystable for the canonical polarization.

\smallskip\noindent\emph{Keeping the curve symmetry on a chart.}
Take an affine \'etale chart of $\cB$ through $C$ and its $p$-fold
fiber product over $\cB$. This is an affine scheme since the diagonal
of $\cB$ is finite. Cyclic permutation of the factors fixes the lift
given by the same point in each factor with identifications by the
successive powers of $\sigma$. Indeed changing the common
identification by $\sigma$ realizes the cyclic permutation. Thus we
have an $H$-equivariant chart $B$ with the specified action on the
central curve, choosing the cyclic direction accordingly.
A representable global resolution pulls back to an $H$-equivariant
resolution on $Z_B=Z\times_{\cB}B$. This equivariance is forced by
base change from the stack. On this chart and after further
\'etale localization the source is a smooth algebraic space,
and properness and the smallness inequalities persist.

Use the Simpson frame scheme $P$ of the proof of
Lemma~\ref{lem:localfine}, before dividing by scalars. Its frames
identify a fixed vector space of dimension $l$ with
$H^0(C,F\otimes M\otimes A^m)$ for $m\gg0$, and likewise in families
\cite[pp.~65--66, 71--72]{Sim}. Thus $[P/L]$, for $L=\mathrm{GL}_l$,
is the unrigidified semistable stack on this chart and $P\mathbin{/\mkern-6mu/}L=Z_B$.
Here a double slash denotes the good quotient. The central scalars
act trivially on $P$. The line bundles $M,A$ come from the universal
curve and their linearizations give a commuting $H$-action on $P$.
The frame point $x$ over $(C,F)$ has closed $L$-orbit and stabilizer
in $L\times H$ equal to $T\rtimes H$, with $T=(\mathbb G_m)^p$
acting by the summand scalars. The splitting comes from the
linearization of $F$. The frame scheme is smooth at $x$ by the
deformation calculation in Lemma~\ref{lem:localfine}.

Write $N_x=T_xP/T_x(Lx)$. The equivariant slice theorem
\cite[Theorem~4.5]{AHR1} for $L\times H$ gives an affine
$(T\rtimes H)$-scheme $W$ with fixed point $w$, an equivariant
\'etale map $(W,w)\to(N_x,0)$ and an \'etale map
\[
 (L\times H)\times^{T\rtimes H} W\simeq L\times^T W\longrightarrow P .
\]
Consequently $[W/T]\to[P/L]$ and $[W/T]\to[N_x/T]$ are
representable and \'etale at the indicated point, preserve its
stabilizer $T$ and send its closed orbit to closed orbits.
By the fundamental lemma \cite[Theorem~3.14]{AHR2} they give
\'etale maps near the image of $w$,
\[
 Z_B\ \longleftarrow\ W\mathbin{/\mkern-6mu/}T\
       \longrightarrow\ N_x\mathbin{/\mkern-6mu/}T .
\]
These maps are $H$-equivariant. In the left map the $L$-part of a
lift in $T\rtimes H$ disappears on taking the $L$-quotient.
Only the torus is divided out on the slice. Shrink equivariantly at
the fixed point. It suffices to produce \eqref{eq:arc} on the right.

\smallskip\noindent\emph{Two quotient calculations.}
The normal representation $N_x$ is the tangent space of deformations
of the pair $(C,F)$, since the chart of curves is \'etale and
the framing accounts for the orbit. The local-to-global sequence
and node coordinates of \cite[\S7.1, (7.1)--(7.8)]{CMKV2} give
one pair of coordinates $a_e,b_e$ at each nonfree node, with
opposite characters $\lambda_v/\lambda_w,\lambda_w/\lambda_v$
for its two components $v,w$. The curve smoothing parameter there
is $a_e b_e$. The locally trivial part accounts for deformations of
the pointed components and their line bundles, on which $T$ acts
trivially. The tangent sequence splits equivariantly because
$T\rtimes H$ is linearly reductive. Thus a smooth representation
factor can be left at zero in the arc. The action on node variables
is induced by transport of the two branches. The opposite weights
distinguish their lines, and bases transported around the orbits
remove any scalar factors since $\sigma^p=1$.

For $p=2$ all $g+1$ nodes are fixed with exchanged branches, so
$\sigma$ swaps $a_i,b_i$ for each $i$. The quotient is the cone of
matrices $Q=(a_i b_j)$ of rank at most one with transpose action.
Indeed every balanced monomial is a product of entries, and every
such matrix factors. Its nonzero locus is smooth by solving in a
chart with one nonzero pivot. The divisor of $Q_{11}$ is the sum of
the loci of zero first row and zero first column. Both are prime
divisors, each of multiplicity one as seen on pivot charts, and
transpose interchanges them. Set every entry equal to $s$.

For odd $p$ orient the edges cyclically and choose $a_i,b_i$ in
cyclic order. Invariance of a monomial says that the exponent
difference for $a_i,b_i$ is constant in $i$. Hence the quotient is
\[
 x=\prod_i a_i,\quad y=\prod_i b_i,\quad t_i=a_i b_i,\qquad
 xy=\prod_i t_i .
\]
Indeed after removing all paired factors the remaining monomial is
a power of $x$ or $y$, giving the sole displayed relation.
Rotation fixes $x,y$ and cycles the $t_i$. The divisor of $x$ is
the sum of the $p$ prime divisors $\{x=t_i=0\}$, each generically
reduced by the equation. Take $x=s$, $y=s^{p-1}$ and all $t_i=s$.
In both cases the generic point is regular and \eqref{eq:arc} holds.
This rules out a global proper small resolution.

Conversely, take the global $A,M$ from the proof of
Lemma~\ref{lem:localfine}, with $M$ a high positive power of the log
dualizing line bundle. When $n\ge1$ use the first marking as the global
section in that proof. For $n=0$ and $\gcd(\chi,2g-2)=1$ take instead
\[
                 A_t=(1-t)A+t\,\frac{h}{2g-2}\,\omega .
\]
Here $u=\chi+\deg M$ is coprime to $2g-2$. On any nonempty proper
subcurve $D$ one has $0<\deg_D\omega<2g-2$. Hence the endpoint
threshold $u\deg_D\omega/(2g-2)$ is nonintegral. Every equality at
$t=0$ is broken and all initially strict integer inequalities persist
for sufficiently small positive rational $t$, uniformly by finiteness
of the graph types. Clearing denominators gives a global adjacent
fine space $V$ and a contraction $r:V\to Z$. It is representable
and proper, and smallness holds by Lemma~\ref{lem:localfine} on charts.

Finally the absolute coarse space $V_{\rm c}$ of this fine
Deligne--Mumford stack is projective by \cite[Theorem 5.3.1]{Cooper}
as applied in \cite[Theorem 3.6]{Wu}. The map
$V\to Z\times V_{\rm c}$ is representable and proper, and quasi-finite
since a coarse point determines a single geometric isomorphism class
and the target has finite stabilizers. Thus it is finite. Pulling back
an ample line bundle from $V_{\rm c}$ gives a global $r$-ample line
bundle, as required.
\end{proof}

There is also a line bundle explanation of the projective obstruction.
Let $q\colon\mathfrak J\to Z$ be the rigidified semistable stack and
$\xi$ the symmetric polystable point above. On charts $q$ is a good
moduli map, since removing the common scalar gerbe leaves exact
pushforward of quasi-coherent sheaves and the structure sheaf
unchanged. The character group of the relative stabilizer at $\xi$
is $\{(a_v)\in\mathbb Z^p:\sum_v a_v=0\}$. Its $H$-invariant part
is zero. A global relatively ample line on a small resolution would
restrict to a line on $Z_{\rm reg}$ whose pullback extends to the
smooth stack $\mathfrak J$ by \cite[Lemma~11.13]{Alper}. At $\xi$
its relative character would be invariant under the full stabilizer,
hence trivial. On an affine chart neighborhood of $q(\xi)$ in the
good space, a nonzero section on the closed residual gerbe then lifts
by exactness. Its zero set has closed image missing $q(\xi)$, by
uniqueness of the closed orbit in that fiber
\cite[Theorem~4.16 and proof of Theorem~10.3]{Alper}. After shrinking,
the line is trivial there on the stack, and on the regular open of
the good space by the projection formula. This trivialization extends
across codimension two on the resolution. The quotient cones above
are singular at the origin by the tangent dimension, so the fiber
there has positive dimension by normality and properness. Triviality
contradicts ampleness on that fiber.

\section*{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and check proofs, verify calculations, and draft and revise the manuscript. The author takes full responsibility for the content of this paper.

\begingroup
\small\raggedright

\endgroup

\medskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textbf{Yexu Xing}\\[3pt]
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}\par

\end{document}